\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\newcommand{\leanrepo}{\url{https://github.com/xttglobal/entropy-cone-not-semialgebraic}}
\hypersetup{pdftitle={The almost-entropic cone of four random variables is not semialgebraic},pdfauthor={Julius Chandler}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\rd}{\operatorname{read}}
\newcommand{\HH}{\mathrm H}
\newcommand{\II}{\mathrm I}
\newcommand{\Del}{\Delta}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cE}{\mathcal E}
\newcommand{\Bpos}{\mathcal B}
\newcommand{\Bfull}{\mathcal B_{\mathrm{full}}}
\begin{document}
\title[The almost-entropic cone of four random variables is not semialgebraic]{The almost-entropic cone of four random variables\protect\\
is not semialgebraic}
\author{Julius Chandler}
\address{XTT, Dubai, United Arab Emirates}
\email{contact@xtt.com}
\urladdr{https://orcid.org/0009-0002-4023-0380}
\renewcommand{\urladdrname}{{\itshape ORCID}}
\thanks{The results, proofs and Lean formalisation in this paper were produced by AI systems in research directed by the author at XTT}
\date{14 December 2026}

\begin{abstract}
The closure of the set of entropy vectors of four jointly distributed
finite random variables is not semialgebraic: it is not a finite Boolean
combination of polynomial inequalities with real coefficients. The same
holds for every number of variables from four on and for the dual cone of
linear information inequalities. For four variables it also holds in
every neighbourhood of every point of the cone at which the Ingleton
deficit and the four conditional errors vanish. Neither the cone nor its
dual is a projection of a semialgebraic set, so neither has a finite
semidefinite representation, and every expansion of the real field that
defines the cone defines a function of exponential growth.

The proof starts from a failure of stability for Ingleton's inequality.
A bipartite graph whose edges are partitioned into induced matchings
gives four random variables whose Ingleton deficit and four
conditional-information errors can be computed exactly, and a sphere
construction makes the deficit exceed any fixed multiple of the errors.
This solves the G\'omez--Mej\'ia--Montoya problem. If each error is at
most $\varepsilon$ times the mutual information of the principal pair, the
largest possible normalized deficit is at least a constant multiple of
$\varepsilon\log(1/\varepsilon)/\log\log(1/\varepsilon)$. Hence the upper
bound of order $\varepsilon\log(1/\varepsilon)$ of Matveev and
Romashchenko is tight up to the iterated logarithm. Bipartite graphs with
$N$ vertices on each side and at least $N^{1/2+\delta}$ edge-disjoint
induced matchings of linear size, for a fixed $\delta>0$, would remove the
iterated logarithm; whether such graphs exist is an open problem.

We also bound the cost of approximating the cone. A nonempty compact
plane set described by $s$ real polynomials of degree at most $d$ stays at Hausdorff
distance at least $\exp(-\exp(1000\,m\log(m+2)))$, where
$m=(s+1)(\max(1,d)+1)^2$, from a normalized projection of the cone.
In the other direction, $O(\varepsilon^{-1/2})$ half-planes, or one
polynomial of degree $O(\varepsilon^{-1/2}\log(1/\varepsilon))$, reach
accuracy $\varepsilon$. The main results are formalized in Lean 4.
\end{abstract}

\maketitle

\section{Introduction}

Entropy methods replace random variables by the joint entropies of their
subsets. This makes information inequalities and optimization accessible,
provided one can describe which entropy vectors are possible. For at most
three variables, finitely many Shannon inequalities describe the closure
of the set of entropy vectors completely; see~\cite{ZY}. At four
variables this finite linear description breaks down: Zhang and Yeung
found a non-Shannon inequality~\cite{ZY}, and Mat\'u\v{s} proved that the
closure is not polyhedral~\cite{Matus}.

The next question, raised by Chan and Grant~\cite{ChanGrant}, is whether
finitely many nonlinear inequalities suffice. G\'omez, Mej\'ia and
Montoya~\cite{GMM} proposed a strategy for a negative answer in the
polynomial case: they reduced it to the statement that a certain
conditional form of Ingleton's inequality admits no linear stability
estimate. That statement has since been called the
G\'omez--Mej\'ia--Montoya problem~\cite{BoegeProfiles,BB}. An earlier
claimed solution~\cite{MMwithdrawn} was withdrawn because of a flaw in the
proof of its main result, and the question whether the closure is
semialgebraic has remained open~\cite{BoegeProfiles,CC,MR,BB}. We solve the
problem and obtain the negative answer.

Write $C_n=\overline{\Gamma_n^*}\subseteq\R^{2^n-1}$ for the closure of the
set of entropy vectors of all $n$-tuples of jointly distributed random
variables with finite alphabets, and put $C=C_4$. Alphabets are arbitrary
finite sets and probabilities are arbitrary real numbers. The set $C_n$ is
a closed convex cone, the \emph{almost-entropic cone}. Entropies use
natural logarithms. A subset of $\R^k$ is \emph{semialgebraic} if it is a
finite Boolean combination of sets $\{P>0\}$ and $\{P=0\}$ with $P$ a real
polynomial.

\begin{theorem}\label{thm:cone}
The almost-entropic cone $C$ of four random variables is not semialgebraic
over $\R$.
\end{theorem}

\begin{corollary}\label{cor:all-orders}
For every integer $n\geq4$, the almost-entropic cone $C_n$ is not
semialgebraic over $\R$. In particular, $C_n$ is not polyhedral.
\end{corollary}
\begin{proof}
Let $\pi$ retain the coordinates indexed by nonempty subsets of the first
four variables. Restricting a convergent sequence of entropy vectors gives
$\pi(C_n)\subseteq C_4$. Conversely, append $n-4$ copies of the first
variable to every law in a sequence converging to $h\in C_4$. The entropy
vectors converge to the point $\iota(h)$ with
\[
 \iota(h)_I=h_{f(I)},\qquad f(j)=j\ (j\leq4),\quad f(j)=1\ (j>4),
\]
for nonempty $I\subseteq\{1,\ldots,n\}$. Then $\iota(h)\in C_n$ and
$\pi(\iota(h))=h$, so $\pi(C_n)=C_4$. Linear images of semialgebraic sets
are semialgebraic, and polyhedra are semialgebraic.
\end{proof}

The obstruction is local and survives lifting. It persists in every open
neighbourhood of every point of $C$ at which the functionals $J$ and
$\Del$ defined below vanish, including the entropy vectors of four
independent and of four identical variables
(Corollary~\ref{cor:local}). Finitely many auxiliary real variables do not
help: neither $C_n$ nor its dual cone is a projection of a semialgebraic
set, and so neither has a finite semidefinite representation
(Corollary~\ref{cor:representations}). Beyond polynomials, every expansion
of the ordered real field that defines $C$ defines a positive function of
at least exponential growth (Corollary~\ref{cor:growth}); no o-minimality
hypothesis is needed.

\subsection*{Ingleton's inequality is not stable}

For four random variables in the order $(U,V,A,B)$ define
\begin{align}
 \Del(U,V;A,B)
 &=\II(U:V)-\II(U:V\mid A)-\II(U:V\mid B)-\II(A:B),
 \label{eq:delta}\\
 J(U,V;A,B)
 &=\II(U:A\mid V)+\II(V:A\mid U)
   +\II(U:B\mid V)+\II(V:B\mid U). \label{eq:J}
\end{align}
These are linear functions of the entropy vector. We call $\Del$ the
\emph{Ingleton deficit}; Ingleton's inequality is $\Del\leq0$. It holds
for linearly representable laws and fails in general. We write
$e_1,e_2,e_3,e_4$ for the four summands of $J$, in the order of
\eqref{eq:J}, and call them the \emph{errors}. We also put
\[
 M=\II(U:V),\qquad T=\HH(U,V,A,B).
\]
On the whole cone $C$, the condition $J=0$ implies
$\Del\leq0$~\cite{DFZ,GMM}; see Lemma~\ref{lem:upper}. One may hope that
this implication is stable:
that small errors force a proportionally small deficit. It is not.

\begin{theorem}\label{thm:main}
For every real $K\geq0$ there exist four jointly distributed random
variables $(U,V,A,B)$ with finite alphabets such that $J>0$ and $\Del>KJ$.
\end{theorem}

The coefficient is chosen before the law and its alphabets. Since the
errors are nonnegative, no four finite coefficients give a weighted linear
bound $\Del\leq\sum_ik_ie_i$ either.
In the terminology of Kaced and Romashchenko~\cite{KR}, the conditional
inequality ``$J=0$ implies $\Del\leq0$'' is \emph{essentially
conditional}. Whether it is so is the G\'omez--Mej\'ia--Montoya problem as
stated in~\cite[Section~2.3]{BB}; see also~\cite[Remark~2.1]{BoegeProfiles}.
Theorem~\ref{thm:main} answers it in the affirmative.

The witnesses come from graphs. Let a bipartite graph have its edges
partitioned into induced matchings, the colour classes. Take a uniformly
random edge, and an independent uniformly random binary mask with one bit
for each colour. The variable $U$ is the mask and $V$ is the mask with the
bit of the edge's colour flipped. The variable $A$ consists of the left
endpoint, the mask outside the set of colours present at that endpoint,
and one parity bit on that set; $B$ is defined in the same way from the
right endpoint. Because the colour classes are induced matchings, the two
colour sets of an edge meet exactly in its own colour. Hence $A$ and $B$
together recover everything, while the flipped bit changes each parity in a
way that does not depend on which colour of the set was flipped.
Proposition~\ref{prop:table} computes the entropies that enter $\Del$ and
the errors, thirteen of the fifteen: with $X$,
$Y$, $Z$ the two endpoints and the colour of the random edge and $\cE$ the
edge set,
\begin{gather*}
 e_1=e_2=\HH(X)+\HH(Z)-\log|\cE|,\qquad
 e_3=e_4=\HH(Y)+\HH(Z)-\log|\cE|,\\
 \Del=3\log|\cE|-\HH(Z)-2\HH(X)-2\HH(Y).
\end{gather*}
Thus dense induced matchings give small errors, and many colours on few
vertices give a large deficit. Induced matchings obtained from sets
without three-term arithmetic progressions, as in the theorem of Ruzsa and
Szemer\'edi~\cite{RS}, have both properties; we use spheres in an integer
box, in the manner of Behrend~\cite{Behrend}. The combinatorial input is
classical. The contribution is its conversion into one probability law in
which all four errors are controlled at once.

\subsection*{The size of the instability}

Define the supremum over all finite laws, with arbitrary finite alphabets
and real probabilities,
\begin{equation}\label{eq:modulus}
 \omega(\varepsilon)=\sup\left\{
 \frac{\Del}{M}: M>0,\quad e_i\leq\varepsilon M\ (1\leq i\leq4)
 \right\}.
\end{equation}
Theorem~\ref{thm:main} says that $\omega(\varepsilon)/\varepsilon$ is
unbounded as $\varepsilon\to0$. In the other direction, Matveev and
Romashchenko~\cite[Theorem~C]{MR} proved
$\omega(\varepsilon)=O(\varepsilon\log(1/\varepsilon))$, and asked whether
this is tight. The next theorem shows that it is, up to an iterated
logarithm.

\begin{theorem}\label{thm:stability}
For every real $0<\varepsilon\leq e^{-1200}$, with
$L=\log(1/\varepsilon)$,
\[
 \varepsilon\,\frac{0.4\,L-\frac{119}{15}\log L-82}{\frac73\log L+24}
 \ \leq\ \omega(\varepsilon)\ \leq\
 \frac{2}{\log2}\,\varepsilon L+\varepsilon+2\varepsilon^2 .
\]
The upper bound holds for every $0<\varepsilon\leq1$, and for every point
of $C$ with $M>0$ whose four errors are at most $\varepsilon M$.
\end{theorem}

The lower bound is the new part. It is asymptotic to
$\tfrac{6}{35}\,\varepsilon L/\log L$ and positive throughout the stated
range, so the two sides differ by a factor of order
$\log L=\log\log(1/\varepsilon)$. The short construction behind
Theorem~\ref{thm:main} already gives $\varepsilon L/(240\log L)$ for
$\varepsilon\leq e^{-8192}$ (Proposition~\ref{prop:box-stability}). The
constant in Theorem~\ref{thm:stability} comes from lattice points in thin
spherical shells (Theorem~\ref{thm:thin-shell}): for every large $N$ they
give a graph on $N+N$ vertices with at least $N^{7/10}$ induced matchings
whose average size is $N$ divided by a power of $\log N$. The upper bound
is not new in order, and not in its leading constant: it follows from a
family of linear inequalities of Dougherty, Freiling and
Zeger~\cite[Theorem~10]{DFZ}, as noted in~\cite{MR}, and an explicit form
is in~\cite[Theorem~3]{Csirmaz}. We include a self-contained proof with
the constants displayed (Lemma~\ref{lem:upper} and
Proposition~\ref{prop:dyadic}), because the proof of
Theorem~\ref{thm:cone} rests on these inequalities.

The remaining factor is tied to a problem in extremal graph theory. If the
matchings could be taken of linear size, the lower bound would have the
order of the upper bound.

\begin{proposition}\label{prop:conditional}
Let $0<\alpha<1$ and $\delta>0$. Suppose that for every sufficiently large
integer $N$ there is a bipartite graph with at most $N$ vertices on each
side whose edge set is partitioned into at least $N^{1/2+\delta}$ induced
matchings of average size at least $\alpha N$. Then there is
$\varepsilon_0>0$ such that for every $0<\varepsilon\leq\varepsilon_0$
\[
 \frac{\delta}{2\log(1/\alpha)}\,\varepsilon\log(1/\varepsilon)
 \ \leq\ \omega(\varepsilon)\ \leq\
 \frac{2}{\log2}\,\varepsilon\log(1/\varepsilon)+\varepsilon+2\varepsilon^2 .
\]
Consequently, if for every $c>0$ there are arbitrarily small
$\varepsilon>0$ with $\omega(\varepsilon)<c\,\varepsilon\log(1/\varepsilon)$,
then no such family of graphs exists, for any $\alpha$ and $\delta$.
\end{proposition}

Graphs whose edges are partitioned into induced matchings go back to
Ruzsa and Szemer\'edi~\cite{RS}. Whether a graph on $n$ vertices can have
polynomially many pairwise disjoint induced matchings of size linear in
$n$ is open. The best construction known has $n^{\Omega(1/\log\log n)}$
such matchings~\cite{FLNRRS}, and the best upper bounds for a general
linear size are only slightly smaller than $n$~\cite{Fox,FHS}; Fox, Huang
and Sudakov call closing this gap a challenging
question~\cite{FHS}. By the same paper, a graph on $n$ vertices has only
boundedly many pairwise disjoint induced matchings with at least $cn$
edges each when $c>1/4$. An averaging argument then shows that the
hypothesis of Proposition~\ref{prop:conditional} can hold only for
$\alpha\leq1/2$. Proposition~\ref{prop:conditional} ties the
remaining factor $\log\log(1/\varepsilon)$ to this problem. A lower bound
of order $\varepsilon\log(1/\varepsilon)$ would follow from graphs that
are not known to exist. In the contrapositive, an upper bound of smaller
order, even along a sequence $\varepsilon\to0$, would show that for
infinitely many $N$ no bipartite graph with $N$ vertices on each side has
an edge partition into $N^{1/2+\delta}$ induced matchings of average size
$\alpha N$, a statement far beyond the known upper bounds. We do not
prove a converse: a lower bound of order
$\varepsilon\log(1/\varepsilon)$ for $\omega$ is not shown to produce such
graphs. The reduction concerns the laws of Section~\ref{sec:palette}
only; we do not know whether other laws give larger deficits.

\subsection*{The cost of approximation}

Since no finite polynomial description of $C$ is exact, one may ask how
the size of a description must grow with its accuracy. We measure this on
compact normalizations of the cone. Put
\begin{equation}\label{eq:target}
 \Bfull=\{h\in C:T(h)=1\},\qquad
 \Bpos=\{h\in\Bfull:\Del(h)\geq0\},
\end{equation}
and consider the two plane sets
\begin{equation}\label{eq:full-target}
 Q=\{(J(h)/4,\Del(h)):h\in\Bfull\},\qquad
 S=\{(J(h)/4,\Del(h)):h\in\Bpos\}=Q\cap\{(x,y):y\geq0\}.
\end{equation}
Thus $S\subseteq[0,1]^2$ records the attainable positive deficit against
the total error, per unit of total entropy, and $Q$ includes negative
deficits. Both are compact and convex. Distances are Hausdorff distances
$d_H$ for the maximum norm.

We say that a set $E\subseteq\R^k$ has \emph{format} $(s,d)$ if it is a
finite Boolean combination of sign conditions on at most $s$ distinct real
polynomials, each of total degree at most $d$. The coefficients are
arbitrary real numbers, a polynomial may be used repeatedly, and the
Boolean combination may be arbitrarily long.

\begin{theorem}\label{thm:approximation}
Let $s,d\geq0$ be integers and put
\[
 D=\max(1,d),\qquad N=(D+1)^2,\qquad m=(s+1)N,\qquad
 c(m)=1000\,m\log(m+2).
\]
Every nonempty compact set $E\subseteq\R^2$ of format $(s,d)$ satisfies
\begin{equation}\label{eq:complexity-floor}
 d_H(E,S)\geq\eta_{s,D}\geq\exp\bigl(-\exp(c(m))\bigr),
\end{equation}
where $\eta_{s,D}>0$ is the explicit number in \eqref{eq:rate-constants}.
Consequently, if $0<\varepsilon\leq e^{-1}$ and $d_H(E,S)\leq\varepsilon$,
then
\begin{equation}\label{eq:complexity-budget}
 \log\log(1/\varepsilon)\leq c(m)
 =1000(s+1)(D+1)^2\log\bigl((s+1)(D+1)^2+2\bigr).
\end{equation}
In particular, for affine-linear polynomials,
\begin{equation}\label{eq:linear-budget}
 \log\log(1/\varepsilon)\leq4000(s+1)\log(4s+6).
\end{equation}
All these bounds hold with $Q$ in place of $S$, with the same constants.
\end{theorem}

One error floor works for every choice of coefficients, and the
coefficients may change arbitrarily with the accuracy. The theorem covers
inner and outer approximations and approximations with neither containment
property; $E$ need not be convex. The constants are conservative, and the
bound becomes informative only at extremely small errors. Its proof uses
the laws of Section~\ref{sec:sphere} quantitatively: because their total
entropy is only $d^{O(d)}$ when $\Del/J$ is at least $d/40$, they give
boundary points of $S$ of controlled height, and a finite list of such
points, chosen before the coefficients, separates the monomials of every
polynomial of degree at most $D$.

Section~\ref{sec:templates} extends the lower bound to descriptions with
auxiliary real variables, with an explicit arithmetic cost in the number
of polynomials, their degree and the number of auxiliary variables, both
for $Q$ and for the fifteen-coordinate base $\Bfull$
(Theorems~\ref{thm:template-gap} and~\ref{thm:lifted-format}). For a
single polynomial inequality in the fifteen entropy coordinates,
Theorem~\ref{thm:direct-projection} gives a floor
$\tfrac1{16}\exp(-\exp(c(m)))$ with $m=2\,[8(d+7)]^{65536}$, a polynomial
in the degree $d$.

In the other direction, the following constructions show how much is
possible.

\begin{proposition}\label{prop:polygon-upper}
For every integer $q\geq1$ there is a nonempty compact convex set
$E\supseteq S$ with $d_H(E,S)\leq1/q^2$ which is the intersection of at
most $24q+4$ closed half-planes. It has format $(24q+5,1)$.
\end{proposition}

Thus $24\lceil\varepsilon^{-1/2}\rceil+5$ affine-linear polynomials
suffice for every $0<\varepsilon\leq1$. The exponent is the classical rate
of Dudley for the approximation of planar convex
sets~\cite{Dudley,HarPeledJones}; we give explicit constants in the
description model of Theorem~\ref{thm:approximation}. The construction
selects supporting points of $S$ existentially. It does not compute them
and does not decide membership in the cone.

\begin{proposition}\label{prop:single-polynomial-upper}
For every integer $q\geq1$, put
\[
 D_q=64q\bigl(\lfloor\log_2(24q+4)\rfloor+1\bigr).
\]
There is a real polynomial $P$ of total degree at most $D_q$ such that
$E=\{z\in\R^2:P(z)\leq0\}$ is nonempty and compact, $Q\subseteq E$ and
$d_H(E,Q)\leq3/q^2$. For $S$ the same degree bound gives a compact set
$\{P\leq0\}\supseteq S$ with error at most $1/q^2$. These sets have format
$(1,D_q)$. For the full base $\Bfull\subseteq\R^{15}$, one real polynomial
of total degree at most
\[
 D^{(15)}_q=128q\bigl(\lfloor\log_2((90q+1)^{15})\rfloor+1\bigr)
\]
defines a nonempty compact set $E\supseteq\Bfull$ with
$d_H(E,\Bfull)\leq1/q^2$.
\end{proposition}

Thus one polynomial of degree $O(\varepsilon^{-1/2}\log(1/\varepsilon))$
suffices, also for the fifteen-coordinate base. The construction amplifies
the supporting inequalities by Chebyshev polynomials, a classical
device; see for example~\cite{ChanChebyshev}. The sublevel set is not asserted to
be convex.

For a single inequality that defines an outer or a convex approximation
there is a much stronger lower bound, which comes from the corner of the
base at three independent sources.

\begin{proposition}\label{prop:one-polynomial-outer-lower}
Let $P\in\R[h_1,\ldots,h_{15}]$ have total degree at most $d\geq0$, and
suppose that $E=\{h:P(h)\leq0\}$ is compact and contains $\Bfull$. Then
\begin{equation}\label{eq:outer-degree-floor}
 d_H(E,\Bfull)\geq\frac1{4\cdot256^d}\geq\exp\bigl(-8(d+1)\bigr).
\end{equation}
Consequently $d_H(E,\Bfull)\leq\varepsilon$ with $\varepsilon>0$ requires
$8(d+1)\geq\log(1/\varepsilon)$.

Alternatively, suppose that $E$ is nonempty, compact and convex, without
assuming $\Bfull\subseteq E$. Then
\begin{equation}\label{eq:convex-degree-floor}
 d_H(E,\Bfull)\geq\frac1{16\cdot256^d}\geq\exp\bigl(-8(d+1)\bigr),
\end{equation}
and again $d_H(E,\Bfull)\leq\varepsilon$ requires
$8(d+1)\geq\log(1/\varepsilon)$.
\end{proposition}

The outer version does not require convexity, and the convex version
permits inner approximations; convexity is required of the sublevel set,
not of $P$. For this class of descriptions the necessary degree is at
least of order $\log(1/\varepsilon)$ and the sufficient degree is
$O(\varepsilon^{-1/2}\log(1/\varepsilon))$. For general descriptions the
gap between Theorem~\ref{thm:approximation} and
Proposition~\ref{prop:polygon-upper} is far larger, and we do not know
the true order.

\subsection*{Related work}

The reduction of semialgebraicity to the stability problem is due to
G\'omez, Mej\'ia and Montoya~\cite{GMM}. The implication is stated
in~\cite[Theorem~4.6.6]{GomezThesis}, where the statement of
Theorem~\ref{thm:main} is posed as Problem~4.6.2; see also Remark~2.1
of~\cite{BoegeProfiles} on the formulation in~\cite{GMM}.
Matveev and Romashchenko note that tightness of their upper bound would
imply that the cone is not semialgebraic, with reference to~\cite{GMM}
and to an unpublished lecture of Csirmaz~\cite{MR}; a similar remark is
in~\cite{CC}. For the reduction, failure of linear stability is enough,
and tightness is not needed. We do not rely on these earlier arguments.
Section~\ref{sec:cone} gives
a complete and elementary proof that Theorem~\ref{thm:main} and
Lemma~\ref{lem:upper} imply Theorem~\ref{thm:cone}, and this proof is the
one that is formalized. What was missing was the family of laws. The set
of entropy vectors itself, before closure, fails to be semialgebraic for a
simpler reason, already for three variables~\cite{GomezThesis}; the content
of Theorem~\ref{thm:cone} is about the closure.

Kaced and Romashchenko proved that several conditional forms of
Ingleton's inequality with two conditional independence assumptions are
essentially conditional~\cite{KR}. Boege completed the classification of
the inclusion-minimal sets of conditional independence assumptions that imply Ingleton's
inequality, and proved essential conditionality in the one case with two
assumptions that~\cite{KR} does not cover~\cite{Boege}. The condition
$J=0$ consists of four such assumptions, and a counterexample to linear
stability must keep all four errors small at once. Stability of Ingleton's
inequality under these and weaker hypotheses is the subject
of~\cite{MR,Csirmaz}; Theorem~\ref{thm:stability} complements their upper
bounds. For a fixed principal pair, the attainable values of the three
remaining terms of $\Del$ are studied in~\cite{CCregion}. In~\cite{MRspectral} it is shown that Ingleton's inequality holds,
up to a logarithmic term, when the principal pair is a uniformly random
edge of a bipartite graph with a large spectral gap. In our laws the
support of $(U,V)$ is contained in the edge set of a hypercube, where this
condition fails.

For Gaussian random variables the situation is different. Boege and
Bouthat~\cite{BB} show that the Gaussian analogue of the conditional
inequality ``$J=0$ implies $\Del\leq0$'' is not essentially conditional,
and that the cone of valid Gaussian information inequalities of order at
least four is not semialgebraic over the rational numbers.
Theorem~\ref{thm:cone} concerns discrete variables and arbitrary real
coefficients. We are not aware of earlier quantitative lower bounds
for the approximation of $C$ by polyhedra or by semialgebraic sets, or of
an earlier use of induced matchings in this context.

\subsection*{Formal verification and organization}

The main results of this paper are formally verified in Lean~4 with
Mathlib. The Lean project, with build instructions and a table matching
each result to its Lean declaration, is at \leanrepo.

Section~\ref{sec:palette} computes the entropies of the law attached to an
induced-matching family, and Section~\ref{sec:sphere} applies it to spheres
in a box and proves Theorem~\ref{thm:main}. Section~\ref{sec:upper} proves
the upper bounds on the deficit. Section~\ref{sec:cone} proves
Theorem~\ref{thm:cone}, and Section~\ref{sec:consequences} its local,
representation and definability consequences. Section~\ref{sec:stability}
proves a first lower bound for $\omega$ and
Proposition~\ref{prop:conditional}, and Section~\ref{sec:thin-shell}
constructs the thin-shell family and completes the proof of
Theorem~\ref{thm:stability}. Sections~\ref{sec:approximation}
and~\ref{sec:templates} contain the approximation bounds.
Section~\ref{sec:formal} states exactly what is formalized.

\section{Induced matchings and the palette law}\label{sec:palette}

\subsection*{Induced-matching families}

An \emph{induced-matching family} consists of finite sets $\cX$, $\cY$
and $\Gamma$, a nonempty set of edges $\cE\subseteq\cX\times\cY$, and a
colouring $\gamma:\cE\to\Gamma$ with the following two properties.
\begin{enumerate}
\item Two distinct edges of the same colour have no common endpoint.
\item If $(x,y')$ and $(x',y)$ are edges of the same colour $c$ and
$(x,y)\in\cE$, then $\gamma(x,y)=c$.
\end{enumerate}
Thus every colour class $\gamma^{-1}(c)$ is a matching, and it is an
induced matching of the bipartite graph $(\cX,\cY,\cE)$: an edge of the
graph joining two vertices covered by the class belongs to the class.
Colours that occur on no edge are allowed. No regularity, equal class
size or group structure is assumed.

For $x\in\cX$ and $y\in\cY$ define the \emph{palettes}
\[
 P_x=\{\gamma(x,y'):(x,y')\in\cE\},\qquad
 P'_y=\{\gamma(x',y):(x',y)\in\cE\}.
\]

\begin{lemma}\label{lem:palettes}
For every edge $(x,y)\in\cE$ with colour $z=\gamma(x,y)$,
\[
                    P_x\cap P'_y=\{z\}.
\]
Moreover each of the pairs $(x,y)$, $(x,z)$ and $(y,z)$ determines the
edge.
\end{lemma}
\begin{proof}
The colour $z$ belongs to both palettes. If $t\in P_x\cap P'_y$, there are
edges $(x,y')$ and $(x',y)$ of colour $t$, and property~(2) applied to the
edge $(x,y)$ gives $z=t$. An edge is the pair of its endpoints. By
property~(1) there is at most one edge of colour $z$ at $x$, and at most
one at $y$.
\end{proof}

\subsection*{The law}

Sample an edge $(X,Y)$ uniformly from $\cE$ and put $Z=\gamma(X,Y)$.
Independently of the edge, sample a uniform mask $G\in\F_2^{\Gamma}$. For
a set of colours $P\subseteq\Gamma$ define
\[
 \rd_P(g)=\left(g\big|_{\Gamma\setminus P},\ \sum_{t\in P}g_t\right),
\]
where the second coordinate is in $\F_2$. Write $\mathbf 1_z$ for the mask
that is one at $z$ and zero elsewhere. The four observations are
\begin{equation}\label{eq:law}
 \begin{split}
       U&=G,\qquad V=G+\mathbf 1_Z,\\
       A&=(X,\rd_{P_X}(G)),\qquad
       B=(Y,\rd_{P'_Y}(G)).
 \end{split}
\end{equation}
This is one finite probability law. Its latent space has
$|\cE|\,2^{|\Gamma|}$ equally likely atoms $(G,X,Y)$. No limit and no
closure point enters its definition.

\begin{lemma}\label{lem:mask}
If $P\cap P'=\{z\}$, the pair $(\rd_P(g),\rd_{P'}(g))$ determines $g$.
If $z\in P$, then
\begin{equation}\label{eq:flip}
       \rd_P(g+\mathbf 1_z)=\rd_P(g)+(0,1).
\end{equation}
Here the zero in $(0,1)$ denotes the component outside $P$.
\end{lemma}
\begin{proof}
Every coordinate other than $z$ lies outside $P$ or outside $P'$, so it
is reported by at least one of the two readouts. After these bits are
known, the parity on $P$ recovers the remaining bit $g_z$. Flipping a bit
inside $P$ changes no outside bit and changes the parity by one, proving
\eqref{eq:flip}.
\end{proof}

\begin{lemma}\label{lem:recovery}
The pair $(A,B)$ determines the latent atom $(G,X,Y)$. So does each of
the triples $(U,V,A)$ and $(U,V,B)$. Consequently every triple of the four
observations determines the latent atom.
\end{lemma}
\begin{proof}
The labels in $A$ and $B$ give $X$ and $Y$, hence the edge and its colour
$Z$. Lemma~\ref{lem:palettes} and Lemma~\ref{lem:mask} then recover $G$.
From $U$ and $V$ one obtains $V-U=\mathbf 1_Z$, which identifies $Z$, and
$U=G$. The endpoint label in $A$ or in $B$ now determines the edge by
Lemma~\ref{lem:palettes}. The remaining triples contain $(A,B)$.
\end{proof}

\subsection*{The entropies}

Put $\lambda=|\Gamma|\log2$ and $\eta=\log|\cE|=\HH(X,Y)$. The entropies
$\HH(A)$ and $\HH(B)$ will cancel and need not be computed.

\begin{proposition}\label{prop:table}
The law \eqref{eq:law} has the following entropies.
\begin{center}
\begin{tabular}{ll}
\toprule
Observed subset & Entropy\\
\midrule
$U$;\ \ $V$ & $\lambda$\\
$UV$ & $\lambda+\HH(Z)$\\
$UA$;\ \ $VA$ & $\lambda+\HH(X)$\\
$UB$;\ \ $VB$ & $\lambda+\HH(Y)$\\
$AB$;\ \ every triple;\ \ $UVAB$ & $\lambda+\eta$\\
\bottomrule
\end{tabular}
\end{center}
Consequently
\begin{equation}\label{eq:scores}
\begin{aligned}
 e_1=e_2&=\HH(X)+\HH(Z)-\eta, &\qquad \Del&=3\eta-\HH(Z)-2\HH(X)-2\HH(Y),\\
 e_3=e_4&=\HH(Y)+\HH(Z)-\eta, &\qquad M&=\lambda-\HH(Z),\qquad T=\lambda+\eta.
\end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
The mask is uniform, so $\HH(U)=\lambda$. Conditional on the edge, the map
$g\mapsto g+\mathbf 1_Z$ is a permutation of the mask space. Hence $V$ is
uniform and independent of the edge, and $\HH(V)=\lambda$. The pair $(U,V)$
and the pair $(G,Z)$ determine each other, so
$\HH(U,V)=\lambda+\HH(Z)$ by independence of $G$ and the edge.

The pair $(U,A)$ and the pair $(G,X)$ determine each other, so
$\HH(U,A)=\lambda+\HH(X)$. Since $Z\in P_X$, equation~\eqref{eq:flip}
gives $\rd_{P_X}(G)=\rd_{P_X}(V)+(0,1)$, which reconstructs $A$ from $X$
and $V$ without knowing $Z$. Thus $(V,A)$ and $(V,X)$ determine each
other, and the independence of $V$ and the edge gives
$\HH(V,A)=\lambda+\HH(X)$. The same arguments with $Y$ and $P'_Y$ give the
two entries involving $B$. Finally Lemma~\ref{lem:recovery} shows that
$(A,B)$, every triple and the whole quadruple determine, and are
determined by, the latent atom, whose entropy is $\lambda+\eta$.

Write $a=\HH(A)$ and $b=\HH(B)$. The table gives
\begin{align*}
 \II(U:V)&=\lambda-\HH(Z),\\
 \II(U:V\mid A)&=\lambda+2\HH(X)-a-\eta,\\
 \II(U:V\mid B)&=\lambda+2\HH(Y)-b-\eta,\\
 \II(A:B)&=a+b-\lambda-\eta,
\end{align*}
and subtracting gives the stated value of $\Del$; the unknown $a$ and $b$
cancel. For the errors,
\[
 \II(U:A\mid V)
 =\HH(UV)+\HH(AV)-\HH(V)-\HH(UAV)=\HH(Z)+\HH(X)-\eta,
\]
and $\II(V:A\mid U)$ has the same value because $\HH(AU)=\HH(AV)$ and
$\HH(U)=\HH(V)$. The two errors involving $B$ are computed in the same
way.
\end{proof}

The errors are mutual informations of the edge variables:
$e_1=\II(X:Z)$ and $e_3=\II(Y:Z)$, because $(X,Z)$ and $(Y,Z)$ each
determine the edge. They are small when an endpoint says little about the
colour, that is, when the matchings are large. Since $Z$ is a function of
the edge, the deficit can be written as
\[
 \Del=\HH(X,Y\mid Z)-2\,\II(X:Y),
\]
the entropy of the edge within its colour class minus twice the dependence
between its endpoints. It is large when the matchings are large and the
graph is dense.

The following crude consequence is all that the quantitative results use.

\begin{lemma}\label{lem:witness-law}
Let $N\geq1$ be an integer and let $\alpha>0$ and $\delta>0$ be real.
Suppose an induced-matching family satisfies
\begin{equation}\label{eq:witness}
 |\cX|\leq N,\qquad |\cY|\leq N,\qquad
 |\cE|\geq\alpha N|\Gamma|,\qquad |\Gamma|\geq N^{1/2+\delta}.
\end{equation}
Then the law \eqref{eq:law} has
\[
 e_i\leq\log(1/\alpha)\quad(1\leq i\leq4),\qquad
 \Del\geq2\delta\log N-3\log(1/\alpha),\qquad
 M\leq\frac{N\log2}{\alpha}.
\]
\end{lemma}
\begin{proof}
We have $\HH(X)\leq\log N$, $\HH(Y)\leq\log N$ and
$\HH(Z)\leq\log|\Gamma|$, while
$\eta\geq\log\alpha+\log N+\log|\Gamma|$. The formulas \eqref{eq:scores}
give $e_i\leq\log N+\log|\Gamma|-\eta\leq\log(1/\alpha)$ and
\[
 \Del\geq3\eta-\log|\Gamma|-4\log N
 \geq2\log|\Gamma|-\log N-3\log(1/\alpha)
 \geq2\delta\log N-3\log(1/\alpha).
\]
Finally $|\cE|\leq|\cX||\cY|\leq N^2$ gives $|\Gamma|\leq N/\alpha$, and
$M\leq\lambda=|\Gamma|\log2$.
\end{proof}

\section{Spheres in a box}\label{sec:sphere}

We now give an explicit induced-matching family with many colours, dense
matchings and few colours in absolute terms. The last property keeps the
mask short and will matter in Section~\ref{sec:approximation}.

Fix an integer $d\geq32$ and put $m=d^4$ and $b=d^3$. Partition
$\{0,\ldots,m-1\}^d$ according to the squared Euclidean norm. There are at
most $d(m-1)^2+1\leq dm^2$ possible values, so some level set $\Sigma$ has
size $k=|\Sigma|$ with
\begin{equation}\label{eq:sphere-size}
                    m^d\leq k\,d\,m^2.
\end{equation}
The set $\Sigma$ lies on a sphere, so it has no nontrivial three-term
arithmetic progression: if $r_1,r_2,r\in\Sigma$ and $r_1+r_2=2r$, then
\[
 \|r_1\|^2+\|r_2\|^2-2\|(r_1+r_2)/2\|^2=\tfrac12\|r_1-r_2\|^2
\]
vanishes, and $r_1=r_2=r$. This is Behrend's observation~\cite{Behrend}.

Let $\Gamma=\{0,\ldots,b-1\}^d$ and $\cX=\cY=\{0,\ldots,m+b-2\}^d$, and
write $\mathbf m=(m-1,\ldots,m-1)$. For $z\in\Gamma$ and $r\in\Sigma$ put
\begin{equation}\label{eq:box-edges}
 x=z+r,\qquad y=z+\mathbf m-r,
\end{equation}
let $\cE$ be the set of all pairs $(x,y)$ obtained in this way, and give
the edge \eqref{eq:box-edges} the colour $z$. Since $x+y=2z+\mathbf m$,
the edge determines $z$ and then $r$. Hence the colouring is well defined
and $|\cE|=b^dk$.

\begin{lemma}\label{lem:box-family}
The sets $\cX$, $\cY$, $\Gamma$, $\cE$ with this colouring form an
induced-matching family.
\end{lemma}
\begin{proof}
For a fixed colour $z$, distinct $r\in\Sigma$ give distinct left endpoints
and distinct right endpoints, which is property~(1). For property~(2), let
$(x,y')$ and $(x',y)$ have colour $c$, and let $(x,y)$ be an edge with
colour $z$ and offset $r$. Then $x=c+r_1$ and $y=c+\mathbf m-r_2$ with
$r_1,r_2\in\Sigma$, while $x=z+r$ and $y=z+\mathbf m-r$. Subtracting,
$r_1-r=z-c=r-r_2$, so $r_1+r_2=2r$. Therefore $r_1=r_2=r$ and $z=c$.
\end{proof}

\begin{lemma}\label{lem:localized}
For every integer $d\geq32$, the law \eqref{eq:law} of the family above
satisfies
\[
 e_i\leq10\log d\quad(1\leq i\leq4),\qquad
 \Del\geq d\log d,\qquad
 M\leq d^{3d},\qquad T\leq8\,d^{3d}.
\]
In particular $J\leq40\log d$.
\end{lemma}
\begin{proof}
The pair $(Z,r)$ is uniform on $\Gamma\times\Sigma$. Put
$q=\HH(Z)=d\log b=3d\log d$ and $\ell=\log k$, so that $\eta=q+\ell$.
Proposition~\ref{prop:table} gives
\[
 e_1=e_2=\HH(X)-\ell,\qquad e_3=e_4=\HH(Y)-\ell,\qquad
 \Del=2q+3\ell-2\HH(X)-2\HH(Y).
\]
Both endpoints take values in a box with $(m+b-1)^d$ points. Since
$m+b=d^4(1+1/d)$ and $\log(1+t)\leq t$,
\[
 \HH(X),\ \HH(Y)\leq d\log(m+b)\leq4d\log d+1.
\]
By \eqref{eq:sphere-size},
$\ell\geq d\log m-\log d-2\log m=(4d-9)\log d$. Because $\log d\geq1$,
\[
 e_i\leq9\log d+1\leq10\log d,
\]
and
\[
 \Del\geq6d\log d+3(4d-9)\log d-4(4d\log d+1)
 =(2d-27)\log d-4\geq d\log d,
\]
where the last step uses $(d-27)\log d\geq4$ for $d\geq32$. Finally
$M=\lambda-q\leq b^d=d^{3d}$, and with $\ell\leq d\log m=4d\log d$,
\[
 T=\lambda+q+\ell\leq d^{3d}+7d\log d\leq8\,d^{3d}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $K\geq0$ and choose an integer $d\geq32$ with $d>40K$.
Lemma~\ref{lem:localized} gives a finite law with
\[
 \Del\geq d\log d>40K\log d\geq KJ.
\]
Every alphabet is finite, and the law is chosen after $K$. Since
$\Del>0$, Lemma~\ref{lem:upper} below, whose proof does not use the
present section, excludes $J=0$. Hence $J>0$.
\end{proof}

\begin{remark}\label{rem:cyclic}
The construction of Ruzsa and Szemer\'edi~\cite{RS} is the case of a
cyclic group: for a set $\Sigma\subseteq\Z/n\Z$ without nontrivial
three-term progressions, $n$ odd, the pairs $(x,y)$ with $x-y\in\Sigma$,
coloured by $x+y$, form an induced-matching family with $n$ colours and
all three of $X$, $Y$, $Z$ uniform. Proposition~\ref{prop:table} then
gives $e_i=\log(n/|\Sigma|)$ and $\Del=3\log|\Sigma|-2\log n$, and
Behrend's sets make $\Del/J$ unbounded. That family has as many colours
as vertices, and with Behrend's sets a ratio $\Del/J$ of order $\rho$
requires $\log n$ of order $\rho^2$. Restricting the colours to a small
box, as above, reaches the ratio $d/40$ with $\log|\Gamma|=3d\log d$,
which is of order $\rho\log\rho$. The price is that the endpoints are no
longer uniform, which Proposition~\ref{prop:table} accommodates.
\end{remark}

\section{Upper bounds for the deficit}\label{sec:upper}

The construction is complemented by linear inequalities that bound the
deficit on the whole cone. The results of this section are not new in
substance. The family \eqref{eq:dyadic-family} below is a variant of the
family of Dougherty, Freiling and Zeger~\cite[Theorem~10]{DFZ}, which has
the same multiplier $2^{r+1}-1$ and error coefficients of the same order
$r2^r$. The resulting stability estimate of order
$\varepsilon\log(1/\varepsilon)$ is Theorem~C of~\cite{MR}, with an
explicit constant in~\cite[Theorem~3]{Csirmaz}, and the leading term of
Proposition~\ref{prop:dyadic} can also be obtained by optimizing the
parameter in~\cite[Theorem~10]{DFZ}. We give a short self-contained proof
by conditional copies, with all constants, because the later sections and
the formal development use these exact forms.

All inequalities in this section hold for arbitrary finite joint laws, and
the linear ones therefore hold on $C$. Observed tuples may overlap or repeat. For a tuple $W$ of further
random variables put
\[
 q(W)=\II(U:V\mid W),\qquad
 s(W)=\II(U:W\mid V)+\II(V:W\mid U),\qquad g=-\Del.
\]
Thus $J=s(A)+s(B)$, and $q(W)=M$, $s(W)=0$ when $W$ is constant. We use
conditional copies: a new copy of a tuple $W$ over a retained tuple $R$ has
the same joint law with $R$ as $W$ has, and is conditionally independent
of all old variables given $R$. For finite laws it is obtained by sampling
from the conditional distribution independently. All old marginals are
retained.

\begin{lemma}\label{lem:upper}
For every $h\in C$ with $J(h)>0$,
\[
       2\Del(h)\leq5J(h)\log\bigl(e+M(h)/J(h)\bigr).
\]
If $J(h)=0$, then $\Del(h)\leq0$.
\end{lemma}
\begin{proof}
We first prove, for every integer $r\geq0$, every finite joint law and
every tuple $W$,
\begin{equation}\label{eq:family}
 (2^{r+1}-1)g+q(W)+c_rJ+(2^{r+1}-1)s(W)\geq0,
 \qquad c_r=(r-1)2^r+1.
\end{equation}
Replace $W$ by a conditional copy over $(U,V)$, retaining $U,V,A,B$. This
preserves every term in \eqref{eq:family} and gives
$W\perp(A,B)\mid(U,V)$.

Under this conditional independence the following Shannon-type
inequalities hold:
\begin{align}
 g+q(W)+s(W)&\geq0,\label{eq:common}\\
 q(AW)+q(BW)&\leq q(W)+g+s(W),\label{eq:contract}\\
 s(AW)&\leq s(A)+s(W),\label{eq:star}
\end{align}
with the analogue of the last inequality for $B$. To check the first two,
put $\phi=\HH(W\mid UV)$ and $\psi=\HH(W\mid U)+\HH(W\mid V)$, so that
$s(W)=\psi-2\phi$. Expanding entropies gives
\begin{align*}
 g+q(W)+\psi+\phi
 ={}&\II(U:V\mid WA)+\II(U:V\mid WB)+\II(A:B\mid W)\\
 &+\HH(W\mid UVA)+\HH(W\mid UVB)+\HH(W\mid AB)\\
 &+\II(W:A\mid U)+\II(W:A\mid V)\\
 &+\II(W:B\mid U)+\II(W:B\mid V).
\end{align*}
The first two conditional entropies on the right equal $\phi$ by the
conditional independence, and $\HH(W\mid AB)\geq\HH(W\mid UVAB)=\phi$.
Dropping the nonnegative informations proves \eqref{eq:common}. Keeping
the first two of them and dropping the others gives \eqref{eq:contract}.
Finally
\[
 s(A)+s(W)-s(AW)
 =\II(W:A\mid U)+\II(W:A\mid V)-2\,\II(W:A\mid UV)\geq0,
\]
since the last term vanishes. This proves \eqref{eq:star}.

Inequality~\eqref{eq:common} is \eqref{eq:family} at $r=0$. For the
inductive step, append a conditional copy of $A$ over $(U,V,W)$ and apply
\eqref{eq:family} with $W$ enlarged by that copy. The old $g$ and $J$ are
unchanged, while the new $q$ and $s$ equal $q(AW)$ and $s(AW)$. Use
\eqref{eq:star}. Repeat on a separate extension with a copy of $B$. Adding
the two resulting inequalities and \eqref{eq:contract} proves the next
case, since
\[
 c_{r+1}=2c_r+(2^{r+1}-1),\qquad
 2^{r+2}-1=2(2^{r+1}-1)+1.
\]

Take $W$ constant in \eqref{eq:family}. This gives
\begin{equation}\label{eq:dyadic-family}
 (2^{r+1}-1)\Del\leq M+c_rJ,\qquad r\geq0.
\end{equation}
Adding the Shannon inequality $\Del\leq M$ and dividing by $2^r$,
\begin{equation}\label{eq:discrete-upper}
 2\Del\leq2^{1-r}M+(r-1+2^{-r})J,\qquad r\geq0.
\end{equation}
These inequalities are linear in the entropy vector, so they hold on $C$.
At $J=0$, let $r\to\infty$ to obtain $\Del\leq0$. For $J>0$ put
$z=M/J$. If $z<1$, the bound $\Del\leq M$ suffices. If $z\geq1$, choose
$r=\lceil\log_2 z\rceil$. Then \eqref{eq:discrete-upper} gives
$2\Del\leq(r+2)J$. Since $\log2\geq1/2$ and $\log(e+z)\geq1$,
\[
 r+2\leq\frac{\log z}{\log2}+3\leq5\log(e+z).\qedhere
\]
\end{proof}

When the four errors are bounded individually, the same family gives a
bound with an explicit leading constant.

\begin{proposition}\label{prop:dyadic}
Let $h\in C$ and $0<\varepsilon\leq1$. If $M(h)>0$ and
$e_i(h)\leq\varepsilon M(h)$ for $1\leq i\leq4$, then
\[
 \frac{\Del(h)}{M(h)}\leq
 \frac{2}{\log2}\,\varepsilon\log(1/\varepsilon)+\varepsilon+2\varepsilon^2.
\]
\end{proposition}
\begin{proof}
We have $J\leq4\varepsilon M$. The coefficient of $J$ in
\eqref{eq:discrete-upper} is nonnegative, so for every integer $r\geq0$
\[
 \frac{\Del}{M}\leq2^{-r}+2\varepsilon\,(r-1+2^{-r}).
\]
Put $t=\log(1/\varepsilon)/\log2\geq0$ and $r=\lceil t\rceil$. Then
$2^{-r}\leq\varepsilon$ and $r-1\leq t$, and the right-hand side is at most
$\varepsilon+2\varepsilon t+2\varepsilon^2$.
\end{proof}

\section{From the finite laws to the cone theorem}\label{sec:cone}

The witnesses of Theorem~\ref{thm:main} and the upper bound of
Lemma~\ref{lem:upper} together force a boundary that no polynomial can
follow. The obstruction is elementary and two-dimensional.

\begin{lemma}\label{lem:geometric}
Let $E\subseteq[0,1]^2$ be compact. Suppose that for every integer
$p\geq2$ there is a positive constant $K_p$ such that
\[
           y^p\leq K_p\,x^{p-1}\qquad\text{for all }(x,y)\in E\text{ with }x>0 .
\]
Suppose also that, for every $\rho>0$ and $\theta>0$, the set $E$ contains
a point with $0<x<\theta$, $x\leq y$ and $y>\rho x$. Then $E$ is not
semialgebraic.
\end{lemma}
\begin{proof}
If $E$ were semialgebraic, its frontier would be contained in the zero
set of a nonzero polynomial $P(x,y)$. Indeed, take the product of the
nonzero polynomials in a finite sign description: away from their
zero sets every sign, and therefore membership in $E$, is locally
constant. The description contains a nonzero polynomial, because $E$ is
neither empty nor the whole plane.

For each point supplied by the second hypothesis, take the highest point
of $E$ in the same vertical fibre. It exists by compactness, it belongs to
the frontier of $E$, and it has the same $x$ and a value of $y$ that is at
least as large. In this way choose frontier points $(x_j,y_j)$ with
$x_j>0$, $x_j\to0$ and $y_j/x_j\to\infty$. The bound with $p=2$ implies
$y_j\to0$.

Among the nonzero terms of $P$ choose the term $c\,x^ay^b$ of least total
degree, breaking ties by the least exponent of $x$. We show that every
other monomial of $P$, divided by $x_j^ay_j^b$, tends to zero. A monomial
of the same total degree has a larger exponent of $x$, so its ratio is a
positive power of $x_j/y_j$. For a monomial $x^iy^k$ of higher total
degree put $q=i+k-a-b\geq1$. If $i\geq a$, the ratio is
$(x_j/y_j)^{i-a}y_j^{\,q}$, which tends to zero. Otherwise put $n=a-i>0$.
The ratio is $y_j^{\,n+q}/x_j^{\,n}$. The bound with $p=n+2$ gives
$x_j^{-n}\leq K_{n+2}^{\,n/(n+1)}\,y_j^{-n(n+2)/(n+1)}$, and therefore
\[
 \frac{y_j^{\,n+q}}{x_j^{\,n}}
 \leq K_{n+2}^{\,n/(n+1)}\,y_j^{\,q-n/(n+1)}\longrightarrow0,
\]
because the exponent $q-n/(n+1)$ is positive.
Dividing the equation $P(x_j,y_j)=0$ by $x_j^ay_j^b$ and letting
$j\to\infty$ gives $c=0$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cone}]
Recall the compact base $\Bpos$ of \eqref{eq:target} and its plane image
$S$ of \eqref{eq:full-target}. Every entropy coordinate of a point of
$\Bpos$ lies in $[0,1]$ by monotonicity of entropy, and $\Bpos$ is closed,
hence compact. Each conditional mutual information lies between zero and
$T$, and $0\leq\Del\leq M\leq T$ on $\Bpos$. Consequently
$S\subseteq[0,1]^2$, and $S$ is compact. If $C$ were semialgebraic, then
$\Bpos$ would be semialgebraic, and so would its image $S$ under a linear
map, by the Tarski--Seidenberg theorem.

Write $(x,y)=(J/4,\Del)$. On $\Bpos$ we have $M\leq1$, so
Lemma~\ref{lem:upper} yields, for every point of $S$ with $x>0$,
\begin{equation}\label{eq:S-upper}
 y\leq10x\log\Bigl(e+\frac1{4x}\Bigr)\leq10x\log\frac{e+1}{x}.
\end{equation}
For an integer $p\geq2$ and $u\geq0$, the exponential series gives
$u^p\leq p!\,e^u$. With $u=\log((e+1)/x)\geq0$ we obtain
\[
                    y^p\leq10^p\,p!\,(e+1)\,x^{p-1}
\]
at every point of $S$ with $x>0$. This is the first hypothesis of
Lemma~\ref{lem:geometric}.

For the second, fix $\rho>0$ and $\theta>0$ and put
$K=\max(1,\rho,1/\theta)$. Theorem~\ref{thm:main} supplies a finite
entropy vector $h$ with $J(h)>0$ and $\Del(h)>KJ(h)$. Then $T(h)>0$, and
$h/T(h)$ lies in $C$, because $C$ is a cone, and hence in $\Bpos$. Only
the vector $h$ is asserted to be the entropy vector of a finite law; the
rescaled vector is almost entropic. Its image $(x,y)\in S$ satisfies
\[
        0<x,\qquad y\leq1,\qquad y>4Kx\geq\max(x,\rho x),
        \qquad x<\frac{y}{4K}\leq\frac1{4K}<\theta .
\]
Lemma~\ref{lem:geometric} shows that $S$ is not semialgebraic. This
contradiction proves the theorem.
\end{proof}

\section{Local geometry and exact representations}\label{sec:consequences}

The proof yields a local statement at the whole set where the deficit and
the errors vanish, and not only at the vertex of the cone. In this section
a neighbourhood is an open subset of the ambient space $\R^{15}$ of
entropy coordinates; it need not be semialgebraic.

\begin{corollary}\label{cor:local}
Let $a\in C$ satisfy $J(a)=\Del(a)=0$. For every open neighbourhood
$O$ of $a$, the set $C\cap O$ is not semialgebraic over $\R$. In
particular this holds at the entropy vector of four independent finite
random variables, and of four identical finite random variables.
\end{corollary}
\begin{proof}
Choose $r>0$ such that the closed coordinate cube
\[
       D=\{h:|h_I-a_I|\leq r\text{ for every nonempty }I\subseteq\{1,2,3,4\}\}
\]
is contained in $O$. Let $\tau_0=\max(1,T(a)+r)$ and set
\[
 K_a=C\cap D\cap\{\Del\geq0\},\qquad
 E_a=\left\{\left(\frac{J(h)}{4\tau_0},\frac{\Del(h)}{\tau_0}\right):
 h\in K_a\right\}.
\]
The set $K_a$ is compact, and $0\leq T(h)\leq\tau_0$ on $K_a$. The
Shannon bounds $0\leq J\leq4T$ and $\Del\leq M\leq T$ therefore give
$E_a\subseteq[0,1]^2$. If $C\cap O$ were semialgebraic, so would be
$K_a=(C\cap O)\cap D\cap\{\Del\geq0\}$ and its linear image $E_a$.

Write $(x,y)=(J(h)/(4\tau_0),\Del(h)/\tau_0)$. For $x>0$,
Lemma~\ref{lem:upper} and $M(h)\leq\tau_0$ imply
\[
 y\leq10x\log\left(e+\frac1{4x}\right)
   \leq10x\log\left(\frac{e+1}{x}\right),
\]
where the last inequality uses $x\leq1$. As in the proof of
Theorem~\ref{thm:cone}, this gives
$y^p\leq10^p\,p!\,(e+1)\,x^{p-1}$ for every integer $p\geq2$.

Fix $\rho>0$ and $\theta>0$, and put $K=\max(1,\rho,1/\theta)$.
Theorem~\ref{thm:main} gives a finite entropy vector $v$ with
$J(v)>0$ and $\Del(v)>KJ(v)$. Put $\hat v=v/T(v)\in C$. Every coordinate
of $\hat v$ lies in $[0,1]$. Since $C$ is a convex cone,
\[
                           h=a+(r/2)\hat v\in C\cap D.
\]
Both functionals vanish at $a$, so $J(h)=(r/2)J(\hat v)>0$ and
$\Del(h)=(r/2)\Del(\hat v)>KJ(h)$. Thus $h\in K_a$, and its image
satisfies $0<x$, $y\leq1$ and $y>4Kx$. In particular
$x<1/(4K)<\theta$, $x\leq y$ and $\rho x<y$.
Lemma~\ref{lem:geometric} now contradicts the semialgebraicity of $E_a$.

For independent variables all mutual informations in $J$ and $\Del$
vanish. For four identical variables the four errors and both conditional
informations in $\Del$ vanish, while $\II(U:V)=\II(A:B)$. These entropy
vectors therefore satisfy the hypotheses.
\end{proof}

At the origin the local statement follows from Theorem~\ref{thm:cone} by
conic scaling. At nonzero points it is stronger. It does not assert that
$C$ fails to be semialgebraic near every one of its points.

For the representation consequence let $k_n=2^n-1$ and define the cone
of valid linear information inequalities by
\[
 C_n^*=\{c\in\R^{k_n}:c\cdot h\geq0\text{ for every }h\in C_n\}.
\]
By continuity, validity on $C_n$ is equivalent to validity for all finite
joint laws.

\begin{corollary}\label{cor:representations}
For every integer $n\geq4$, neither $C_n$ nor $C_n^*$ is the coordinate
projection of a semialgebraic set in any finite-dimensional real space.
In particular, neither cone has an exact representation by finitely
many linear matrix inequalities with finitely many auxiliary real
variables.
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:all-orders}, $C_n$ is not semialgebraic. The bipolar
theorem for closed convex cones gives
\[
 C_n=(C_n^*)^*
 =\{h:\text{there is no }c\in C_n^*\text{ with }c\cdot h<0\}.
\]
If $C_n^*$ were semialgebraic, the set of pairs
$\{(h,c):c\in C_n^*,\ c\cdot h<0\}$ would be semialgebraic. Projection and
complementation would make $C_n$ semialgebraic, a contradiction. Neither
cone can be a coordinate projection of a semialgebraic set, because such
projections are semialgebraic by the Tarski--Seidenberg theorem.

For the final assertion, a real symmetric matrix is positive
semidefinite exactly when all its principal minors are nonnegative.
A finite list of affine linear matrix inequalities therefore defines
a semialgebraic set in the original and auxiliary coordinates.
Eliminating the auxiliary coordinates by projection proves the claim.
\end{proof}

More generally, quantifier elimination for real closed fields excludes
every finite formula in polynomial sign conditions with finitely many
quantified real variables. This is a restriction on exact algebraic
representations. It does not establish algorithmic undecidability and it
does not rule out convergent approximation schemes;
Sections~\ref{sec:approximation} and~\ref{sec:templates} bound the cost of
the latter. Locally, the same projection argument excludes semialgebraic
lifts of the sets $C\cap O$ of Corollary~\ref{cor:local}.

\subsection*{Beyond polynomial descriptions}

The upper bound and the steep witnesses also obstruct richer description
languages. An expansion $\mathcal R$ of the ordered real field is
\emph{polynomially bounded} if for every function
$f:\R\to\R$ definable in $\mathcal R$ with real parameters there is an
integer $n\geq0$ with $|f(t)|\leq t^n$ for all sufficiently large $t$. A
function is definable when its graph is definable. Definable sets are
closed under Boolean operations and projections.

\begin{corollary}\label{cor:growth}
If an expansion of the ordered real field defines $C$, it defines a
function $F:\R\to(0,\infty)$ satisfying
\[
                 F(r)\geq\frac{\exp(r/10)}{e+1}\qquad(r\geq1).
\]
Consequently, for every $n\geq4$, neither $C_n$ nor $C_n^*$ is
definable, or is the projection of a definable set, in any polynomially
bounded expansion of the ordered real field. The same holds for
$C\cap O$ under the hypotheses of Corollary~\ref{cor:local}.
\end{corollary}
\begin{proof}
If $C$ is definable, so is the compact set $S$ of \eqref{eq:full-target}.
For $r\geq1$ set
\[
 \beta(r)=\max\{x:\text{there exists }y\text{ with }(x,y)\in S
                                             \text{ and }y\geq rx\}.
\]
The set of points of $S$ with $y\geq rx$ is closed, hence compact, and the
proof of Theorem~\ref{thm:cone} gives a point in it with $x>0$. So the
maximum is attained and $\beta(r)>0$. Its graph is definable: writing
$\Phi(r,x)$ for the formula
$\exists y\,((x,y)\in S\ \text{and}\ y\geq rx)$, the graph is given by
\[
 r\geq1,\qquad \Phi(r,x),\qquad
                 \forall u\,\bigl(\Phi(r,u)\Rightarrow u\leq x\bigr).
\]
Define $F(r)=1/\beta(r)$ for $r\geq1$ and $F(r)=1$ for $r<1$. This is a
positive definable function on $\R$. At a maximizing point,
\eqref{eq:S-upper} gives
\[
 r\beta(r)\leq y\leq10\,\beta(r)\log\frac{e+1}{\beta(r)}.
\]
Division by $\beta(r)>0$ and exponentiation give the claimed lower
bound. It eventually exceeds every fixed power of $r$, which contradicts
polynomial boundedness. The formula defining $F$ uses only the field
operations, the order, quantifiers and $S$; the exponential function is
used only to estimate its growth.

For the other cones, recall from the proof of
Corollary~\ref{cor:all-orders} that $C_4$ is a linear image of $C_n$, and
from the proof of Corollary~\ref{cor:representations} that $C_n$ is
definable whenever $C_n^*$ is. Projections of definable sets are
definable. For the local claim use $E_a$ from the proof of
Corollary~\ref{cor:local}: if $C\cap O$ is definable, then $E_a$ is
definable with the cube and $\tau_0$ as real parameters. It has the same
upper bound and the same steep points, so the same maximization applies.
\end{proof}

No assumption of o-minimality is used in this corollary. Its conclusion is
the existence of a definable function with an exponential lower bound. It
does not assert that the exponential function itself is definable, and it
does not exclude descriptions that already allow unrestricted
exponentiation.

\section{Stability at every small error level}\label{sec:stability}

We now turn the families of Sections~\ref{sec:palette}
and~\ref{sec:sphere} into lower bounds for the modulus
$\omega(\varepsilon)$ of \eqref{eq:modulus} at every sufficiently small
real $\varepsilon$, and not only along a sequence. The additional
ingredient is an exact adjustment of $M$ inside the class of finite laws.

\begin{lemma}\label{lem:padding}
Let $(U,V,A,B)$ be a finite law and let $\tau\geq0$ be real. There is a
finite law with the same deficit $\Del$, the same four errors
$e_1,\ldots,e_4$, and with $M$ replaced by $M+\tau$.
\end{lemma}
\begin{proof}
Let $W$ be a finite random variable independent of $(U,V,A,B)$ and append
it to each of the four variables. Every joint entropy of a nonempty subset
increases by $\HH(W)$. A conditional mutual information with a nonempty
condition has coefficients summing to zero, so the four errors,
$\II(U:V\mid A)$ and $\II(U:V\mid B)$ are unchanged. Both $\II(U:V)$ and
$\II(A:B)$ increase by $\HH(W)$, so $\Del$ is unchanged and $M$ becomes
$M+\HH(W)$.

It remains to realize every $\tau\geq0$ as an entropy. Choose an integer
$n$ with $\log n\geq\tau$, and mix the uniform law on $n$ points, with
weight $u\in[0,1]$, with a new atom of weight $1-u$. The entropy
$-u\log u-(1-u)\log(1-u)+u\log n$ is continuous in $u$, vanishes at $u=0$
and equals $\log n$ at $u=1$. By the intermediate value theorem it takes
the value $\tau$.
\end{proof}

The padded law is a finite law with real probabilities. No rescaling in
the cone and no closure point is involved, so the lemma applies to the
supremum \eqref{eq:modulus}, which is taken over finite laws.

\begin{lemma}\label{lem:modulus-witness}
Let $N\geq1$ be an integer, let $0<\alpha<1$ and $\delta>0$ be real, and
put $t=\log(1/\alpha)$. Suppose that an induced-matching family satisfies
\eqref{eq:witness}, and let $0<\varepsilon\leq1$ satisfy
\begin{equation}\label{eq:scale-condition}
 N\varepsilon\log2\leq\alpha\,t .
\end{equation}
Then there is a finite law with
\[
 M=\frac{t}{\varepsilon},\qquad e_i\leq\varepsilon M\quad(1\leq i\leq4),
 \qquad \Del\geq2\delta\log N-3t .
\]
In particular
$\omega(\varepsilon)\geq\varepsilon\,(2\delta\log N-3t)/t$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:witness-law} gives a finite law with $e_i\leq t$ for
every $i$, with $\Del\geq2\delta\log N-3t$, and with
$\II(U:V)\leq N\log2/\alpha$. By \eqref{eq:scale-condition} the last
quantity is at most $t/\varepsilon$. Lemma~\ref{lem:padding} with
$\tau=t/\varepsilon-\II(U:V)\geq0$ gives a finite law with the same four
errors and the same deficit and with $M=t/\varepsilon>0$. Its errors are
at most $t=\varepsilon M$, so it is one of the laws in
\eqref{eq:modulus}, and its ratio is $\Del/M=\varepsilon\Del/t$.
\end{proof}

\begin{proposition}\label{prop:box-stability}
For every real $0<\varepsilon\leq e^{-8192}$, with
$L=\log(1/\varepsilon)$,
\[
 \omega(\varepsilon)\geq\frac{\varepsilon L}{240\log L}.
\]
\end{proposition}
\begin{proof}
We have $L\geq8192$. Since $t\mapsto t/\log t$ is increasing for $t\geq e$,
$L/(12\log L)\geq8192/(12\log8192)>64$. Let
$d=\lfloor L/(12\log L)\rfloor$. Then
\[
 d\geq64,\qquad \frac{L}{24\log L}\leq d\leq\frac{L}{12\log L},\qquad
 d\leq L,
\]
and therefore $3d\log d\leq3d\log L\leq L/4$. Lemma~\ref{lem:localized}
gives a finite law with $e_i\leq10\log d$, $\Del\geq d\log d$ and
$M\leq d^{3d}\leq e^{L/4}$. Put $t=10\log d\geq1$. Then
$M\leq e^{L}\leq t/\varepsilon$, and Lemma~\ref{lem:padding} with
$\tau=t/\varepsilon-M$ gives a finite law with principal information
$t/\varepsilon$, errors at most $t$, and
\[
 \frac{\Del}{t/\varepsilon}\geq\frac{\varepsilon\,d\log d}{10\log d}
 =\frac{\varepsilon d}{10}\geq\frac{\varepsilon L}{240\log L}.\qedhere
\]
\end{proof}

Thus the short construction of Section~\ref{sec:sphere} already gives the
order $\varepsilon L/\log L$. In the terms of
Lemma~\ref{lem:witness-law}, the box family has about $N=d^{4d}$ vertices
on each side, $N^{3/4}$ colours, and matchings of average size $N$ divided
by a power of $\log N$. The size of the constant is governed by that
power. Section~\ref{sec:thin-shell} lowers the power to $7/3$, for every
large $N$, by using lattice points of a thin spherical shell as midpoints of the
edges; this gives the constant of Theorem~\ref{thm:stability}.

\begin{proof}[Proof of Proposition~\ref{prop:conditional}]
We prove the statement under the following formally weaker hypothesis:
there is an integer $N_0$ such that for every integer $N\geq N_0$ some
induced-matching family satisfies \eqref{eq:witness}. A bipartite graph as
in the proposition gives such a family, with the matchings as colour
classes.

Put $t=\log(1/\alpha)$ and $\kappa=\log\bigl(2\log2/(\alpha t)\bigr)$.
For $0<\varepsilon\leq1$ let $L=\log(1/\varepsilon)$ and
\[
 N=\left\lfloor\frac{\alpha t}{\varepsilon\log2}\right\rfloor .
\]
Choose $\varepsilon_0\in(0,1]$ so small that, for
$0<\varepsilon\leq\varepsilon_0$, we have $N\geq\max(N_0,1)$ and
$L\geq\tfrac43\kappa+2t/\delta$. For such $\varepsilon$ the condition
\eqref{eq:scale-condition} holds by the choice of $N$, and since
$\lfloor w\rfloor\geq w/2$ for real $w\geq1$ we have $\log N\geq L-\kappa$.
Hence
\[
 2\delta\log N-3t\geq2\delta L-2\delta\kappa-3t\geq\tfrac12\delta L,
\]
and Lemma~\ref{lem:modulus-witness} gives
$\omega(\varepsilon)\geq\delta\varepsilon L/(2t)$. The upper bound is
Proposition~\ref{prop:dyadic}.

For the last assertion, suppose that for every $c>0$ there are arbitrarily
small $\varepsilon>0$ with
$\omega(\varepsilon)<c\,\varepsilon\log(1/\varepsilon)$. If families as
above existed for some $\alpha$, $\delta$ and $N_0$, the lower bound just
proved would be violated for $c=\delta/(2t)$ at some
$\varepsilon\leq\varepsilon_0$.
\end{proof}

\section{Lattice points in thin spherical shells}\label{sec:thin-shell}

We now construct, for every large $N$, an induced-matching family with at
least $N^{7/10}$ colours whose density is a negative power of $\log N$,
and we deduce the lower bound for $\omega$.

\begin{theorem}\label{thm:thin-shell}
For every integer $N\geq e^{1158}$ there is an induced-matching family
with
\[
 |\cX|\leq N,\qquad |\cY|\leq N,\qquad |\Gamma|\geq N^{7/10},\qquad
 |\cE|\geq\frac{e^{-24}}{(\log N)^{7/3}}\,N\,|\Gamma| .
\]
\end{theorem}

The vertices will be the lattice points of a Euclidean ball of $\Z^n$, the
colours are lattice points $u$ that are far from each other, and the edges
of colour $u$ are the pairs $(a-u,a+u)$ whose midpoint $a$ lies in one
thin spherical shell and is nearly orthogonal to $u$. The dimension $n$
is chosen in terms of $N$.

\subsection*{The family}

Throughout, $n\geq1$ is an integer, and for $x,y\in\R^n$ we write
$\langle x,y\rangle=\sum_ix_iy_i$ and $|x|^2=\langle x,x\rangle$. For an
integer $s\geq0$ let
\[
 \Lambda_n(s)=\{x\in\Z^n:|x|^2<s\},\qquad \ell_n(s)=|\Lambda_n(s)| .
\]
For integers $j\geq0$ and $q\geq1$ and for $u\in\Z^n$ we define the shell
of thickness $n$ and its part that is nearly orthogonal to $u$ by
\[
 \Sigma_j=\{a\in\Z^n: jn\leq|a|^2<(j+1)n\},\qquad
 \Sigma_j(u)=\{a\in\Sigma_j: 2|\langle a,u\rangle|\leq5qn\},
\]
and we write $\sigma_j=|\Sigma_j|$. The set $\Sigma_j(u)$ depends on $q$,
which will be fixed whenever the notation is used.

\begin{lemma}\label{lem:ts-family}
Let $n,q\geq1$ and $j\geq0$ be integers, and let $\Gamma\subseteq\Z^n$ be
a finite set such that $|u|^2\leq5qn$ for every $u\in\Gamma$ and
$|u-u'|^2\geq n$ for all distinct $u,u'\in\Gamma$. Put
\begin{gather*}
 \cX=\cY=\Lambda_n\bigl((j+1)n+10qn\bigr),\\
 \cE=\{(a-u,a+u): u\in\Gamma,\ a\in\Sigma_j(u)\},\qquad
 \gamma(a-u,a+u)=u .
\end{gather*}
Then $|\cE|=\sum_{u\in\Gamma}|\Sigma_j(u)|$, and if $\cE$ is nonempty
this is an induced-matching family.
\end{lemma}
\begin{proof}
An edge $(x,y)=(a-u,a+u)$ determines $a=(x+y)/2$ and $u=(y-x)/2$. Hence
$\gamma$ is well defined, and the edges correspond bijectively to the
pairs $(u,a)$ with $u\in\Gamma$ and $a\in\Sigma_j(u)$, which gives the
number of edges. For such a pair we have $|a|^2<(j+1)n$,
$2|\langle a,u\rangle|\leq5qn$ and $|u|^2\leq5qn$, hence
\[
 |a\pm u|^2=|a|^2\pm2\langle a,u\rangle+|u|^2<(j+1)n+5qn+5qn,
\]
so both endpoints lie in the stated ball. Two edges $(a-u,a+u)$ and
$(a'-u,a'+u)$ of the same colour $u$ with a common left endpoint, or a
common right endpoint, have $a=a'$. Thus every colour class is a matching.

To see that it is induced, let $(x,y')$ and $(x',y)$ be edges of the same
colour $c$, and suppose that $(x,y)$ is an edge, of colour $u$. Write
\[
 (x,y)=(a-u,a+u),\qquad (x,y')=(b-c,b+c),\qquad (x',y)=(b'-c,b'+c),
\]
with $a,b,b'\in\Sigma_j$, and put $w=c-u$. The two expressions for $x$
give $b=a+w$, and the two expressions for $y$ give $b'=a-w$. By the
parallelogram identity and the definition of the shell,
\[
 2|w|^2=|a+w|^2+|a-w|^2-2|a|^2<2(j+1)n-2jn=2n .
\]
Thus $|c-u|^2<n$, and the separation of $\Gamma$ forces $c=u$.
\end{proof}

The thinness of the shell enters only through the last display: three
lattice points $a-w$, $a$, $a+w$ of one shell $\Sigma_j$ have $|w|^2<n$.

\subsection*{Class sizes}

A colour class is large because the inner products $\langle a,u\rangle$,
for $a$ in a shell, are small on average.

\begin{lemma}\label{lem:ts-moment}
Let $F\subseteq\Z^n$ be a finite set that is invariant under changing the
sign of any one coordinate and under exchanging any two coordinates. Then
for every $u\in\Z^n$
\[
 n\sum_{a\in F}\langle a,u\rangle^2=|u|^2\sum_{a\in F}|a|^2 .
\]
Consequently, if $q\geq1$ and $0\leq j<(n+1)q$ are integers and
$u\in\Z^n$ has $|u|^2\leq5qn$, then
\[
 5n\,|\Sigma_j(u)|\geq(n-4)\,\sigma_j .
\]
\end{lemma}
\begin{proof}
For $i\neq i'$ the sign change of the $i$th coordinate is an involution
of $F$ that replaces $a_ia_{i'}$ by $-a_ia_{i'}$, so
$\sum_{a\in F}a_ia_{i'}=0$. The exchange of the $i$th and $i'$th
coordinates is an involution of $F$ that replaces $a_i^2$ by $a_{i'}^2$,
so $\mu=\sum_{a\in F}a_i^2$ does not depend on $i$. Therefore
\[
 \sum_{a\in F}\langle a,u\rangle^2
 =\sum_{i,i'}u_iu_{i'}\sum_{a\in F}a_ia_{i'}=\mu\,|u|^2,
 \qquad \sum_{a\in F}|a|^2=n\mu .
\]

The shell $\Sigma_j$ is defined by a condition on $|a|^2$, so it has both
invariance properties. Every $a\in\Sigma_j\setminus\Sigma_j(u)$ has
$\langle a,u\rangle^2>(5qn/2)^2$, and every $a\in\Sigma_j$ has
$|a|^2<(j+1)n\leq(n+1)qn$. Hence
\[
 \frac{25q^2n^2}{4}\,|\Sigma_j\setminus\Sigma_j(u)|
 \leq\sum_{a\in\Sigma_j}\langle a,u\rangle^2
 =\frac{|u|^2}{n}\sum_{a\in\Sigma_j}|a|^2
 \leq5q\cdot(n+1)qn\,\sigma_j ,
\]
that is, $|\Sigma_j\setminus\Sigma_j(u)|\leq\frac{4(n+1)}{5n}\sigma_j$.
It follows that
$|\Sigma_j(u)|\geq\bigl(1-\frac{4(n+1)}{5n}\bigr)\sigma_j
=\frac{n-4}{5n}\sigma_j$.
\end{proof}

\subsection*{Reduction to three counts of lattice points}

\begin{lemma}\label{lem:ts-three-counts}
Let $n\geq4$, $q\geq1$ and $N\geq1$ be integers and let $\alpha>0$ be
real. Suppose that
\begin{align}
 \ell_n\bigl((n+11)qn\bigr)&\leq N, \label{eq:ts-side}\\
 5\alpha Nqn&\leq(n-4)\bigl(\ell_n((n+1)qn)-\ell_n(nqn)\bigr),
 \label{eq:ts-dens}\\
 N^{7/10}\,\ell_n(n)&\leq\ell_n(5qn). \label{eq:ts-col}
\end{align}
Then there is an induced-matching family with $|\cX|\leq N$,
$|\cY|\leq N$, $|\Gamma|\geq N^{7/10}$ and $|\cE|\geq\alpha N|\Gamma|$.
\end{lemma}
\begin{proof}
\emph{Colours.} Call a subset of $\Z^n$ separated if
$|u-u'|^2\geq n$ for all its distinct elements $u,u'$, and let $\Gamma$
be a separated subset of $\Lambda_n(5qn)$ of largest cardinality. Every
$v\in\Lambda_n(5qn)$ has $|v-u|^2<n$ for some $u\in\Gamma$: if
$v\in\Gamma$ take $u=v$, and otherwise $\Gamma\cup\{v\}$ would be a larger
separated subset. Hence the $|\Gamma|$ translates $u+\Lambda_n(n)$,
$u\in\Gamma$, cover $\Lambda_n(5qn)$, and \eqref{eq:ts-col} gives
\[
 |\Gamma|\,\ell_n(n)\geq\ell_n(5qn)\geq N^{7/10}\,\ell_n(n).
\]
Since $\ell_n(n)\geq1$, we get $|\Gamma|\geq N^{7/10}$.

\emph{The shell.} The $q$ shells $\Sigma_j$ with $nq\leq j<(n+1)q$
partition $\Lambda_n((n+1)qn)\setminus\Lambda_n(nqn)$. We fix one of them
with
\[
 q\,\sigma_j\geq\ell_n((n+1)qn)-\ell_n(nqn).
\]

\emph{The family.} Every $u\in\Gamma$ has $|u|^2<5qn$, so
Lemma~\ref{lem:ts-family} applies to $n$, $q$, $j$ and $\Gamma$. Its
vertex sets are contained in $\Lambda_n((n+11)qn)$, because
$j+1\leq(n+1)q$, and they have at most $N$ elements by
\eqref{eq:ts-side}. By Lemma~\ref{lem:ts-moment},
$5n|\cE|=\sum_{u\in\Gamma}5n|\Sigma_j(u)|\geq(n-4)\sigma_j|\Gamma|$.
Multiplying by $q$ and using the choice of $j$ and \eqref{eq:ts-dens},
\[
 5nq\,|\cE|\geq(n-4)\,q\sigma_j\,|\Gamma|
 \geq(n-4)\bigl(\ell_n((n+1)qn)-\ell_n(nqn)\bigr)|\Gamma|
 \geq5\alpha Nqn\,|\Gamma| .
\]
Thus $|\cE|\geq\alpha N|\Gamma|>0$; in particular $\cE$ is nonempty.
\end{proof}

\subsection*{Lattice points in balls}

It remains to find $n$ and $q$ satisfying
\eqref{eq:ts-side}--\eqref{eq:ts-col}. All three conditions concern
numbers of lattice points in balls, and we estimate these by volumes.

\begin{lemma}\label{lem:ts-cube}
Let $n\geq1$ and let $\kappa_n$ be the volume of the Euclidean unit ball
of $\R^n$. For every integer $s\geq0$,
\[
 \ell_n(s)\leq\kappa_n\bigl(\sqrt s+\tfrac12\sqrt n\bigr)^n,
 \qquad\text{and}\qquad
 \ell_n(s)\geq\kappa_n\bigl(\sqrt s-\tfrac12\sqrt n\bigr)^n
 \quad\text{if } 4s\geq n .
\]
Let moreover $n=2k$ be even, so that $\kappa_n=\pi^k/k!$, and put
$\nu_n=\kappa_nn^k=(2\pi k)^k/k!$. Then for every integer $m\geq1$
\begin{equation}\label{eq:ts-cube}
 \nu_n\bigl(\sqrt m-\tfrac12\bigr)^n\leq\ell_n(mn)
 \leq\nu_n\bigl(\sqrt m+\tfrac12\bigr)^n ,
\end{equation}
and
\begin{equation}\label{eq:ts-nu}
 \nu_n\leq(2\pi e)^k,\qquad \nu_{n+2}\leq2\pi e\,\nu_n,\qquad
 2\pi e<17.08 .
\end{equation}
\end{lemma}
\begin{proof}
The cubes $x+[-\frac12,\frac12)^n$ with $x\in\Z^n$ are pairwise disjoint,
have volume one and cover $\R^n$, and every point of such a cube is at
distance at most $\frac12\sqrt n$ from its centre $x$. The cubes centred
at the points of $\Lambda_n(s)$ therefore lie in the open ball of radius
$\sqrt s+\frac12\sqrt n$ about the origin. Their total volume is
$\ell_n(s)$ and the volume of the ball is
$\kappa_n(\sqrt s+\frac12\sqrt n)^n$, which gives the upper bound.
Conversely, a point $y$ with $|y|<\sqrt s-\frac12\sqrt n$ lies in the
cube of a lattice point $x$ with $|x|\leq|y|+\frac12\sqrt n<\sqrt s$, that
is, with $x\in\Lambda_n(s)$. So the open ball of radius
$\sqrt s-\frac12\sqrt n$ is covered by the cubes centred at the points of
$\Lambda_n(s)$, which gives the lower bound.

For $n=2k$ and $s=mn$ we have
$\sqrt s\pm\frac12\sqrt n=\sqrt n\,(\sqrt m\pm\frac12)$ and
$(\sqrt n)^n=n^k$, so \eqref{eq:ts-cube} is the first part. The number
$k^k/k!$ is one term of the series of $e^k$, so $k^k/k!\leq e^k$ and
$\nu_n\leq(2\pi e)^k$. Next,
$\nu_{n+2}/\nu_n=2\pi(k+1)^k/k^k=2\pi(1+1/k)^k\leq2\pi e$. Finally
$\pi<3.1416$ and $e<2.7183$ give $2\pi e<17.08$.
\end{proof}

\subsection*{The dimension and the shell parameter}

For an even integer $n\geq2$ and an integer $q\geq1$ put
\[
 \Phi_n(q)=\ell_n\bigl((n+11)qn\bigr),\qquad
 q^{*}_n=\bigl\lceil64\,(n+11)^{7/3}\bigr\rceil .
\]
Thus $\Phi_n(q)$ is the left-hand side of \eqref{eq:ts-side}.

\begin{lemma}\label{lem:ts-scale}
Let $N\geq e^{1158}$ be an integer. There are an even integer
$n=2k\geq100$ and an integer $q\geq1$ such that
\[
 \Phi_n(q)\leq N<\Phi_n(q+1),\qquad
 64\,(n+11)^{7/3}\leq q\leq10^4\,n^{7/3},\qquad n\leq\log N .
\]
\end{lemma}
\begin{proof}
\emph{The base.} We have $111^7<59360^3$ (the two integers are
$207\,616\,015\,289\,871$ and $209\,161\,465\,856\,000$), hence
$q^{*}_{100}<64\cdot59360+1<3.8\cdot10^6$, and
$\sqrt{111\,q^{*}_{100}}<20538$ because $111\cdot3.8\cdot10^6<20538^2$.
By \eqref{eq:ts-cube} and \eqref{eq:ts-nu} with $n=100$ and
$m=111\,q^{*}_{100}$,
\[
 \Phi_{100}(q^{*}_{100})
 \leq\nu_{100}\bigl(\sqrt{111\,q^{*}_{100}}+\tfrac12\bigr)^{100}
 <\bigl(17.08\cdot20538.5^2\bigr)^{50}<e^{1150},
\]
where the last step uses $17.08\cdot20538.5^2<7.21\cdot10^9$ and
$e^{23}>9.7\cdot10^9$. Hence $\Phi_{100}(q^{*}_{100})\leq N$.

\emph{Choice of $n$.} For all $n$ and $q$ the $3^n$ points of
$\{-1,0,1\}^n$ belong to $\Lambda_n((n+11)qn)$, so $\Phi_n(q)\geq3^n$.
Therefore the set of even integers $n\geq100$ with
$\Phi_n(q^{*}_n)\leq N$ is finite, and it contains $100$. Let $n=2k$ be
its largest element. Then
\begin{equation}\label{eq:ts-nmax}
 \Phi_n(q^{*}_n)\leq N<\Phi_{n+2}(q^{*}_{n+2}).
\end{equation}

\emph{Choice of $q$.} The points $(i,0,\dots,0)$ with $i\geq0$ and
$i^2\leq q$ belong to $\Lambda_n((n+11)qn)$, so $\Phi_n(q)>\sqrt q$.
Therefore the set of integers $q\geq1$ with $\Phi_n(q)\leq N$ is finite,
and it contains $q^{*}_n$ by \eqref{eq:ts-nmax}. Let $q$ be its largest
element. Then $\Phi_n(q)\leq N<\Phi_n(q+1)$ and
$q\geq q^{*}_n\geq64(n+11)^{7/3}$. Moreover $3^n\leq\Phi_n(q)\leq N$ and
$\log3>1$ give $n\leq\log N$.

\emph{The upper bound for $q$.} Write $q'=q^{*}_{n+2}$,
$d=\sqrt{(n+11)q}$ and $d'=\sqrt{(n+13)q'}$. By \eqref{eq:ts-cube} in
dimension $n$ with $m=(n+11)q$, by \eqref{eq:ts-nmax}, and by
\eqref{eq:ts-cube} and \eqref{eq:ts-nu} in dimension $n+2$ with
$m=(n+13)q'$,
\begin{equation}\label{eq:ts-max}
 \nu_n\bigl(d-\tfrac12\bigr)^n\leq\Phi_n(q)\leq N<\Phi_{n+2}(q')
 \leq\nu_{n+2}\bigl(d'+\tfrac12\bigr)^{n+2}
 \leq2\pi e\,\nu_n\bigl(d'+\tfrac12\bigr)^{n+2}.
\end{equation}
Suppose, for a contradiction, that $q>10^4n^{7/3}$. Then
$d^2>10^4n^{10/3}$. On the other hand
$q'<64(n+13)^{7/3}+1\leq65(n+13)^{7/3}$ and $n+13\leq1.13\,n$, and
$1.13^{10}<1.51^3$, so
\[
 d'^2\leq65\,(n+13)^{10/3}<65\cdot1.51\,n^{10/3}.
\]
Both $d$ and $d'$ are at least $10$, because $d^2\geq111$ and
$d'^2\geq113$, so $(d-\frac12)^2\geq0.95^2d^2=0.9025\,d^2$ and
$(d'+\frac12)^2\leq1.05^2d'^2=1.1025\,d'^2$. Consequently
\[
 \frac{(d-\frac12)^2}{(d'+\frac12)^2}
 >\frac{0.9025\cdot10^4}{1.1025\cdot65\cdot1.51}>83>e^4 .
\]
Raising this to the power $k$ gives
$(d-\frac12)^n>e^{2n}(d'+\frac12)^n$, and \eqref{eq:ts-max} becomes
\[
 e^{2n}<2\pi e\,\bigl(d'+\tfrac12\bigr)^2
 <17.08\cdot1.1025\cdot65\cdot1.51\;n^{10/3}<1850\,n^4 .
\]
This contradicts $e^{2n}>(2n)^7/7!>n^7/40\geq25000\,n^4$, where the last
step uses $n\geq100$.
\end{proof}

For the rest of the proof of Theorem~\ref{thm:thin-shell} we fix an
integer $N\geq e^{1158}$ and the integers $n=2k$ and $q$ of
Lemma~\ref{lem:ts-scale}, and we put
\[
 \alpha_N=\frac{e^{-24}}{(\log N)^{7/3}},\qquad
 r=\sqrt{(n+11)(q+1)},\qquad \rho=r+\tfrac12 .
\]
We record three consequences of Lemma~\ref{lem:ts-scale}. First,
$N<\Phi_n(q+1)$ and \eqref{eq:ts-cube} with $m=(n+11)(q+1)$ give
\begin{equation}\label{eq:ts-N}
 N<\nu_n\,\rho^n .
\end{equation}
Second, $n+11\geq111$ and $111^{1/3}>4.8$, so the lower bound for $q$
gives
\begin{equation}\label{eq:ts-q}
 q\geq64\cdot111^{4/3}\,n>3\cdot10^4\,n,\qquad
 q\geq64\cdot111^{7/3}>3.7\cdot10^6 .
\end{equation}
Third, the upper bound for $q$ and $n\leq\log N$ give
\begin{equation}\label{eq:ts-alpha}
 \alpha_N\,q\leq10^4e^{-24}\Bigl(\frac{n}{\log N}\Bigr)^{7/3}
 \leq10^4e^{-24}.
\end{equation}

\subsection*{The two counting inequalities}

\begin{lemma}\label{lem:ts-density}
With $N$, $n$, $q$ and $\alpha_N$ as above,
\[
 5\,\alpha_N\,Nqn\leq(n-4)\bigl(\ell_n((n+1)qn)-\ell_n(nqn)\bigr).
\]
\end{lemma}
\begin{proof}
Put $r_0=\sqrt{nq}$ and $r_1=\sqrt{(n+1)q}$, and let
$\rho_0=r_0+\frac12$ and $\rho_1=r_1-\frac12$; recall that
$\rho=r+\frac12$. By \eqref{eq:ts-cube} with $m=(n+1)q$ and with $m=nq$,
\begin{equation}\label{eq:ts-annulus}
 \ell_n((n+1)qn)-\ell_n(nqn)\geq\nu_n\bigl(\rho_1^n-\rho_0^n\bigr).
\end{equation}
We claim that
\begin{equation}\label{eq:ts-radii}
 \rho_1^n-\rho_0^n\geq0.32\,e^{-6}\rho^n .
\end{equation}
By \eqref{eq:ts-q} we have $nq\geq10^4n^2$, so $r_1\geq r_0\geq100\,n$.
Since $n\geq25$, we have
$(1+0.495/n)^2=1+0.99/n+0.245/n^2\leq1+1/n$, that is,
$r_1\geq(1+0.495/n)\,r_0$. Hence
\[
 \rho_1-\rho_0=r_1-r_0-1\geq\frac{0.495\,r_0}{n}-1
 \geq\frac{0.48\,r_0}{n}+\frac{0.24}{n}=\frac{0.48}{n}\,\rho_0 ,
\]
where the second inequality is $0.015\,r_0/n\geq1+0.24/n$. Bernoulli's
inequality now gives
$\rho_1^n\geq(1+0.48/n)^n\rho_0^n\geq1.48\,\rho_0^n$, and so
\[
 \rho_1^n-\rho_0^n\geq\frac{0.48}{1.48}\,\rho_1^n\geq0.32\,\rho_1^n .
\]
Next, $2/q\leq1/n$ gives
\[
 \frac{r^2}{r_1^2}=\Bigl(1+\frac{10}{n+1}\Bigr)\Bigl(1+\frac1q\Bigr)
 \leq1+\frac{10}{n}+\frac{2}{q}\leq1+\frac{11}{n}
 \leq\Bigl(1+\frac{5.5}{n}\Bigr)^2 ,
\]
so $r\leq(1+5.5/n)\,r_1$ and
\[
 \rho-\rho_1=r-r_1+1\leq\frac{5.5\,r_1}{n}+1
 \leq\frac{6\,r_1}{n}-\frac{3}{n}=\frac{6}{n}\,\rho_1 ,
\]
where the second inequality is $0.5\,r_1/n\geq1+3/n$. Hence
$\rho^n\leq(1+6/n)^n\rho_1^n\leq e^6\rho_1^n$, and \eqref{eq:ts-radii}
follows.

By \eqref{eq:ts-annulus}, \eqref{eq:ts-radii} and \eqref{eq:ts-N}, the
right-hand side of the lemma is at least
$0.32\,e^{-6}(n-4)\,\nu_n\rho^n\geq0.32\,e^{-6}(n-4)\,N$. By
\eqref{eq:ts-alpha}, the left-hand side is at most
$5\cdot10^4e^{-24}\,nN$. Finally $e^{18}>2^{18}>2.5\cdot10^5$ and
$n-4\geq0.96\,n$ give
\[
 5\cdot10^4e^{-24}\,n<0.2\,e^{-6}n<0.32\cdot0.96\,e^{-6}n
 \leq0.32\,e^{-6}(n-4). \qedhere
\]
\end{proof}

\begin{lemma}\label{lem:ts-colours}
With $N$, $n$ and $q$ as above,
\[
 N^{7/10}\,\ell_n(n)\leq\ell_n(5qn).
\]
\end{lemma}
\begin{proof}
By \eqref{eq:ts-cube} with $m=1$ and with $m=5q$,
\[
 \ell_n(n)\leq\nu_n\bigl(\tfrac32\bigr)^n=\nu_n\bigl(\tfrac94\bigr)^k,
 \qquad
 \ell_n(5qn)\geq\nu_n\bigl(\sqrt{5q}-\tfrac12\bigr)^{2k}.
\]
By \eqref{eq:ts-N} and \eqref{eq:ts-nu}, $N<(2\pi e)^k\rho^{2k}=\xi^k$,
where $\xi=2\pi e\,\rho^2$. It therefore suffices to prove
\begin{equation}\label{eq:ts-colour-core}
 \tfrac94\,\xi^{7/10}\leq\bigl(\sqrt{5q}-\tfrac12\bigr)^2 ,
\end{equation}
for then
$N^{7/10}\ell_n(n)\leq\nu_n\bigl(\frac94\xi^{7/10}\bigr)^k
\leq\nu_n\bigl(\sqrt{5q}-\frac12\bigr)^{2k}\leq\ell_n(5qn)$.

By \eqref{eq:ts-q} we have $r^2\geq111\,q>10^8$, so $r\geq10^4$, and
$q+1\leq1.000001\,q$. Hence $\rho^2=r^2+r+\frac14\leq1.0002\,r^2$ and
\[
 \xi\leq17.08\cdot1.0002\cdot1.000001\,(n+11)q<17.09\,(n+11)q .
\]
Also $\sqrt{5q}\leq0.01\,q$, so
$(\sqrt{5q}-\frac12)^2\geq5q-\sqrt{5q}\geq4.99\,q$. By
Lemma~\ref{lem:ts-scale}, $64^3(n+11)^7\leq q^3$, and therefore
\[
 \bigl(\tfrac94\,\xi^{7/10}\bigr)^{10}
 <\bigl(\tfrac94\bigr)^{10}\,17.09^7\,(n+11)^7q^7
 \leq\frac{(9/4)^{10}\cdot17.09^7}{64^3}\;q^{10}<(4.99\,q)^{10},
\]
because $(9/4)^{10}\cdot17.09^7<1.42\cdot10^{12}$ and
$4.99^{10}\cdot64^3>2.5\cdot10^{12}$. Taking tenth roots gives
\eqref{eq:ts-colour-core}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:thin-shell}]
Let $N\geq e^{1158}$ be an integer, and let $n\geq100$ and $q$ be given by
Lemma~\ref{lem:ts-scale}. Condition \eqref{eq:ts-side} is the inequality
$\Phi_n(q)\leq N$ of that lemma, condition \eqref{eq:ts-dens} with
$\alpha=\alpha_N$ is Lemma~\ref{lem:ts-density}, and condition
\eqref{eq:ts-col} is Lemma~\ref{lem:ts-colours}. Hence
Lemma~\ref{lem:ts-three-counts} gives an induced-matching family with
$|\cX|,|\cY|\leq N$, $|\Gamma|\geq N^{7/10}$ and
$|\cE|\geq\alpha_NN|\Gamma|$.
\end{proof}

\subsection*{The lower bound for the modulus}

\begin{proposition}\label{prop:stability-lower}
For every real $0<\varepsilon\leq e^{-1200}$, with
$L=\log(1/\varepsilon)$,
\[
 \omega(\varepsilon)\ \geq\ \varepsilon\,
 \frac{0.4\,L-\frac{119}{15}\log L-82}{\frac73\log L+24} .
\]
\end{proposition}
\begin{proof}
We have $L\geq1200$. Put $\theta=\frac73\log L+24$.

\emph{The scale.} Since $\log(L/1200)\leq L/1200-1$ and
$\log1200<7.1$, we have $\log L<6.1+L/1200$, and therefore
\[
 L-\theta>\frac{3593}{3600}\,L-\frac73\cdot6.1-24
 \geq1197.6-38.3>1159 .
\]
Let $N=\lfloor e^{L-\theta}\rfloor$. As $e^{L-\theta}\geq2$, we have
$\frac12e^{L-\theta}\leq N\leq e^{L-\theta}$, so that
\[
 L-\theta-\log2\leq\log N\leq L-\theta ,\qquad
 N\geq\tfrac12e^{1159}\geq e^{1158}.
\]

\emph{The density.} Put $\alpha=e^{-24}(\log N)^{-7/3}$ and
$t=\log(1/\alpha)=\frac73\log\log N+24$. From $1158\leq\log N\leq L$ we
get $24\leq t\leq\theta$; in particular $0<\alpha<1$. Moreover
\[
 N\varepsilon\leq e^{L-\theta}e^{-L}=e^{-\theta}\leq e^{-t}=\alpha ,
\]
and $\log2\leq1\leq t$ gives $N\varepsilon\log2\leq\alpha\,t$.

\emph{Conclusion.} By Theorem~\ref{thm:thin-shell} there is an
induced-matching family with $|\cX|,|\cY|\leq N$,
$|\Gamma|\geq N^{1/2+1/5}$ and $|\cE|\geq\alpha N|\Gamma|$.
Lemma~\ref{lem:modulus-witness} with $\delta=\frac15$ gives a finite law in
\eqref{eq:modulus} with
\[
 \frac{\Del}{M}\geq\varepsilon\Bigl(\frac{0.4\log N}{t}-3\Bigr)
 \geq\varepsilon\Bigl(\frac{0.4\log N}{\theta}-3\Bigr)
 \geq\varepsilon\,\frac{0.4\,(L-\theta)-0.4-3\,\theta}{\theta} .
\]
The second inequality uses $t\leq\theta$ and $\log N\geq0$, and the third
uses $\log N\geq L-\theta-\log2\geq L-\theta-1$. The numerator is
\[
 0.4\,L-3.4\,\theta-0.4=0.4\,L-\tfrac{119}{15}\log L-82 ,
\]
because $3.4\cdot\frac73=\frac{119}{15}$ and $3.4\cdot24+0.4=82$. Here
$3.4=3+2\delta$ combines the term $3t$ of Lemma~\ref{lem:witness-law}
with the loss $2\delta\,\theta$ in $\log N\leq L-\theta$, and the
remaining $0.4=2\delta$ accounts for the rounding of $N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stability}]
The lower bound is Proposition~\ref{prop:stability-lower}. For the upper
bound let $0<\varepsilon\leq1$. Every finite law in \eqref{eq:modulus} has
its entropy vector in $C$, with $M>0$ and $e_i\leq\varepsilon M$, so its
ratio $\Del/M$ is bounded by Proposition~\ref{prop:dyadic}, and the same
proposition gives the bound for all such points of $C$. The set in
\eqref{eq:modulus} is nonempty for every $\varepsilon\geq0$: if $U=V$ is a
uniform bit and $A$, $B$ are constant, then $M=\log2$ and the four errors
vanish. Passing to the supremum proves the theorem.
\end{proof}

\begin{remark}\label{rem:gap}
Two parameters of a family enter these lower bounds. The number of colours
is a power of $N$ with exponent above $\frac12$, and this makes the
deficit in Lemma~\ref{lem:witness-law} of order $\log N$. The density
$\alpha$ bounds the four errors by $\log(1/\alpha)$. In
Theorem~\ref{thm:thin-shell} the density is $e^{-24}(\log N)^{-7/3}$, so
the errors are bounded only by $\frac73\log\log N+24$, and this gives the
denominator $\frac73\log L+24$ of
Proposition~\ref{prop:stability-lower}. With the same number of colours
and a density bounded below by a constant, the same proof would give a
lower bound of order $\varepsilon L$, the order of the upper bound; this
is Proposition~\ref{prop:conditional}. The factor $\log L$ between the two
bounds of Theorem~\ref{thm:stability} is exactly the logarithmic loss in
the density. Families with a number of colours of exponent above
$\frac12$ and matchings of linear average size would remove it. As
recalled in the introduction, whether such families exist is
open~\cite{FLNRRS,FHS}. We do not know whether, conversely, a lower bound
of order $\varepsilon L$ for these laws forces such families to exist.
\end{remark}

\section{The cost of algebraic approximation}\label{sec:approximation}

The boundary obstruction can be quantified without bounding the real
coefficients of an approximating description. For integers $s,d\geq0$, set
\begin{equation}\label{eq:rate-constants}
\begin{gathered}
 D=\max(1,d),\qquad N=(D+1)^2,\qquad m=(s+1)N,\\
 \kappa_D=2^{48}(D+1)^4(N+1)^4,\qquad
 \theta_D=512(51+4D+4N),\qquad
 \lambda_D=30+10\theta_D,\\
 R_0=1,\qquad R_{j+1}=\kappa_D(j+1)^2R_j,\qquad\hbox{so that}\quad
 R_j=\kappa_D^{\,j}(j!)^2,\\
 \xi_{s,D}=\exp\bigl(-\theta_DR_m(m+1)^2\bigr),\qquad
 L_D=ND2^D,\qquad
 \eta_{s,D}=\frac{\xi_{s,D}^{\,D}}{128L_D}>0,
\end{gathered}
\end{equation}
and write
\[
 c(m)=1000\,m\log(m+2).
\]
The scales $R_j$ grow only factorially. We first choose $m$ boundary
points, independently of all polynomial coefficients, and then show that
one of them detects every member of any family of at most $s$ normalized
polynomials of degree at most $D$. A logarithmic estimate on the scale
$R_m$ yields the bound $\eta_{s,D}\geq\exp(-\exp(c(m)))$ in
Theorem~\ref{thm:approximation}.

\subsection*{Finite resources give quantitative boundary points}

For every integer $R\geq1$ there is a point $z=(x,y)\in S\cap\partial S$
satisfying
\begin{equation}\label{eq:effective-frontier}
 \frac1{64(32R)^{96R}}\leq x,\qquad 0<x\leq y\leq1,\qquad Rx<y.
\end{equation}
To see this, put $\ell=32R\geq32$ and let $h\in C$ be the entropy vector
of the finite law of Lemma~\ref{lem:localized} with $d=\ell$, so that
\[
 J(h)\leq40\log\ell,\qquad \Del(h)\geq\ell\log\ell,\qquad T(h)\leq8\ell^{3\ell}.
\]
The lemma gives no lower bound for $J(h)$, so we add a ray on which $J$ is
positive. Let $h_0\in C$ be $1/\log2$ times the entropy vector of the law in which
$U=A$ is one fair bit and $V,B$ are constant. A joint entropy of this law
equals $\log2$ if its subset contains $U$ or $A$, and zero otherwise.
Hence $T(h_0)=1$; among the four summands of $J$ only $\II(U:A\mid V)=1$ is
nonzero, so $J(h_0)=1$; and all four terms of $\Del$ vanish, so $\Del(h_0)=0$.
Since $C$ is a convex cone, $h'=h+h_0$ lies in $C$, and
\[
 1\leq J(h')\leq40\log\ell+1,\qquad \Del(h')\geq\ell\log\ell,\qquad
 T(h')\leq8\ell^{3\ell}+1\leq9\ell^{3\ell},
\]
using $J(h)\geq0$ on $C$. As $\log\ell\geq\log32\geq1$,
\[
 R\,\frac{J(h')}4\leq\frac{R(40\log\ell+1)}4\leq\frac{41}{4}R\log\ell
 <32R\log\ell=\ell\log\ell\leq\Del(h').
\]
In particular $\Del(h')>0$. The bound $\Del\leq\II(U:V)\leq T$ on $C$
then gives $T(h')>0$. Normalize: $h'/T(h')$ lies in $C$, has total
entropy one and positive deficit, so it lies in the base $\Bpos$ of \eqref{eq:target} and
\[
 p=\Bigl(\frac{J(h')}{4T(h')},\ \frac{\Del(h')}{T(h')}\Bigr)\in S.
\]
Its first coordinate is at least $1/(36\ell^{3\ell})>1/(64(32R)^{96R})$, and
the display above says that $R$ times its first coordinate is smaller
than its second. Finally maximize the second coordinate in the vertical
fibre of the compact set $S$ through $p$. This keeps $x$, does not
decrease $y$, and gives a point $z$ of $S$ with no point of $S$ directly
above it, hence $z\in\partial S$. Then $Rx<y$ persists; with $R\geq1$
it gives $x<y$, and $y\leq1$ because $S\subseteq[0,1]^2$. No assertion
that the finite law itself gives a boundary point is needed.

At a point $z=(x,y)$ from \eqref{eq:effective-frontier}, put
\[
 a=-\log x,\qquad b=\log(y/x).
\]
The upper bound \eqref{eq:S-upper} on $S$ gives
\begin{equation}\label{eq:log-boundary}
 \begin{gathered}
 0\leq a\leq512R(1+\log R),\qquad R/10-3\leq a,\\
 0\leq b,\qquad \log R\leq b,\qquad y/x\leq10(3+a).
 \end{gathered}
\end{equation}
Indeed $a\geq0$ and $b\geq0$ because $x\leq y\leq1$, and $\log R\leq b$
because $Rx<y$. From \eqref{eq:effective-frontier} and $\log2\leq1$,
\[
 a\leq\log64+96R\log(32R)\leq6+480R+96R\log R\leq512R(1+\log R).
\]
Since $\log(e+1)\leq3$, the bound \eqref{eq:S-upper} reads
$y/x\leq10(\log(e+1)+a)\leq10(3+a)$. Combined with $R\leq y/x$ it gives
$a\geq R/10-3$.

\subsection*{A finite evaluation principle}

Let $G$ be a positive $n\times n$ matrix whose entries are at least
$\mu>0$. Suppose, whenever $r<t$ and $i<j$, that
\begin{equation}\label{eq:matrix-separation}
 (2n)^2G_{ri}G_{tj}\leq G_{rj}G_{ti}.
\end{equation}
For every real vector $\gamma$ with some $|\gamma_i|=1$, at least one row satisfies
$|\sum_i \gamma_iG_{ri}|\geq\mu/2$.

Indeed, suppose all row sums have absolute value less than $\mu/2$.
In each row let $W_r=\max_i|\gamma_iG_{ri}|\geq\mu$.
There must be two distinct terms, indexed $i_r<j_r$, both strictly
larger than $W_r/(2n)$. Otherwise the remaining terms sum to less than
$W_r/2$, preventing cancellation to a value below $\mu/2$.
For $r<t$ we must have $j_t\leq i_r$: if $i_r<j_t$, multiply
\eqref{eq:matrix-separation} for those columns by $|\gamma_{i_r}\gamma_{j_t}|$.
Its left side exceeds $W_rW_t$, while its right side is at most $W_rW_t$.
Thus $i_t<j_t\leq i_r$ whenever $r<t$. This gives $n$ strictly decreasing
indices $i_r$ among the $n-1$ indices below the last column, a contradiction.
For $n=1$, the row sum already has magnitude at least $\mu$.

The same principle applies to an $m'\times n$ matrix satisfying
\eqref{eq:matrix-separation} for every ordered pair of rows and columns.
Fewer than $n$ rows can have sum of absolute value below $\mu/2$:
otherwise selecting any $n$ such rows in increasing order contradicts
the square-matrix principle. This controls the number of failures of
each polynomial across a common list of points.

\subsection*{Separating monomials on the boundary}

For each $j\geq0$ choose a point $z_j=(x_j,y_j)$ from
\eqref{eq:effective-frontier} at the scale $R=R_j$ of
\eqref{eq:rate-constants}, and write $a_j=-\log x_j$ and
$b_j=\log(y_j/x_j)$. We first bound these coordinates in terms of $j$.
Since $j!\leq(j+1)^j$, $\log2\leq1$ and $\log(t+1)\leq t$ for $t\geq0$,
\[
 \log R_j\leq j\bigl(\log\kappa_D+2\log(j+1)\bigr),\qquad
 \log\kappa_D\leq48+4D+4N,
\]
and therefore
\begin{equation}\label{eq:scale-log}
 1+\log R_j\leq1+j(48+4D+4N)+2j^2\leq(51+4D+4N)(j+1)^2.
\end{equation}
With \eqref{eq:log-boundary} this gives
\begin{equation}\label{eq:chain-bounds}
 \begin{gathered}
 a_j\leq512R_j(1+\log R_j)\leq\theta_DR_j(j+1)^2,\qquad
 \frac{y_j}{x_j}\leq30+10\theta_DR_j(j+1)^2\leq\lambda_DR_j(j+1)^2,\\
 b_j\leq\log\lambda_D+\log R_j+2\log(j+1)
   \leq(\lambda_D+52+4D+4N)(j+1)^2,
 \end{gathered}
\end{equation}
where the last step uses $\log\lambda_D\leq\lambda_D-1$, \eqref{eq:scale-log}
and $2\log(j+1)\leq2j\leq(j+1)^2$.

Writing $g=\log((2N)^2)$, we claim that for every $j\geq0$
\begin{equation}\label{eq:log-separation}
 b_{j+1}-b_j\geq g,\qquad
 a_{j+1}-a_j-D(b_{j+1}-b_j)\geq g.
\end{equation}
The constants were chosen to satisfy
\begin{equation}\label{eq:constant-checks}
 (2N)^2\lambda_D\leq\kappa_D,\qquad
 \theta_D+4D(\lambda_D+52+4D+4N)+4N+3\leq\kappa_D/10,\qquad
 0\leq g\leq4N.
\end{equation}
After substituting $N=(D+1)^2$, the differences of the two sides in the
first two inequalities are polynomials in $D$ with positive coefficients;
the third follows from $\log(2N)\leq2N-1$. For the first claim, the
recurrence gives $\log R_{j+1}=\log\kappa_D+2\log(j+1)+\log R_j$, so
\eqref{eq:log-boundary} at scale $R_{j+1}$ and \eqref{eq:chain-bounds}
at scale $R_j$ give
\[
 b_{j+1}-b_j\geq\log R_{j+1}-\log\lambda_D-\log R_j-2\log(j+1)
 =\log\kappa_D-\log\lambda_D\geq g.
\]
For the second claim, put $\pi_j=R_j(j+1)^2\geq1$. By
\eqref{eq:log-boundary}, $a_{j+1}\geq R_{j+1}/10-3=\kappa_D\pi_j/10-3$.
By \eqref{eq:chain-bounds}, $a_j\leq\theta_D\pi_j$, and, using $b_j\geq0$
and $(j+2)^2\leq4(j+1)^2$,
\[
 D(b_{j+1}-b_j)\leq Db_{j+1}\leq4D(\lambda_D+52+4D+4N)(j+1)^2
 \leq4D(\lambda_D+52+4D+4N)\pi_j.
\]
The second inequality in \eqref{eq:constant-checks} and $\pi_j\geq1$ then
give
\[
 a_{j+1}-a_j-D(b_{j+1}-b_j)\geq(4N+3)\pi_j-3\geq4N\geq g.
\]
This proves \eqref{eq:log-separation}. Summing successive steps, each of
which is at least $g\geq0$, gives
\[
 b_t-b_r\geq g,\qquad a_t-a_r-D(b_t-b_r)\geq g\qquad(r<t).
\]

Order the $n\leq N$ nonzero monomials of a polynomial of degree at most
$D$ by increasing total degree and then increasing $x$ exponent.
Write their exponents as $(k_i,l_i)$ and $\varsigma_i=k_i+l_i$, and evaluate
them at the first $m$ boundary points $z_0,\ldots,z_{m-1}$:
\[
 G_{ri}=x_r^{k_i}y_r^{l_i},\qquad
 \log G_{ri}=-\varsigma_i\,a_r+l_ib_r.
\]
If $i<j$, either $\varsigma_j-\varsigma_i\geq1$ and $l_i-l_j\geq-D$, or
$\varsigma_j=\varsigma_i$ and $l_i-l_j\geq1$. For $r<t$,
\[
 \log\frac{G_{ti}}{G_{tj}}-\log\frac{G_{ri}}{G_{rj}}
 =(\varsigma_j-\varsigma_i)(a_t-a_r)+(l_i-l_j)(b_t-b_r).
\]
In the first case $a_t-a_r\geq g+D(b_t-b_r)\geq0$, so the right side is
at least $a_t-a_r-D(b_t-b_r)\geq g$; in the second case it is at least
$b_t-b_r\geq g$. This proves \eqref{eq:matrix-separation}, even with
$(2N)^2$ in place of $(2n)^2$. Also, since $x_r\leq y_r\leq1$, $\varsigma_i\leq D$,
and $R_r(r+1)^2\leq R_m(m+1)^2$ for $r<m$, the bound
$a_r\leq\theta_DR_r(r+1)^2$ of \eqref{eq:chain-bounds} gives
\[
 G_{ri}\geq x_r^{\varsigma_i}\geq x_r^D\geq\xi_{s,D}^{\,D}.
\]
Normalize each nonzero input polynomial's largest absolute coefficient to one.
For any such polynomial, fewer than $n\leq N$ rows have value below
$\xi_{s,D}^{\,D}/2$. Across at most $s$ polynomials, at most $sN$ rows are
bad for some polynomial. Since $sN<m$, one boundary point $z_r$
satisfies
\begin{equation}\label{eq:polynomial-margin}
 |P_i(z_r)|\geq\xi_{s,D}^{\,D}/2\qquad\hbox{for every input polynomial }P_i.
\end{equation}
The same finite list of boundary points works for every coefficient choice;
the selected row may depend on the family.

\subsection*{From a boundary value to an approximation error}

We use a quantitative boundary transfer. If a nonempty compact set $E$
and a nonempty compact convex set $K$ have $d_H(E,K)<\varepsilon$, then
every $z\in\partial K$ is within $6\varepsilon$ of $\partial E$.
Indeed, choose $p_0\notin K$ within $\varepsilon$ of $z$ and strictly
separate $p_0$ from $K$ by a nonzero linear functional $f$.
Choose $\|v\|_\infty<1$ with $f(v)>\|f\|/2$. The point
$p=p_0+4\varepsilon v$ cannot belong to $E$: a point of $K$ within
$\varepsilon$ of $p$ would contradict separation and the operator-norm
bound. Also $\|p-z\|_\infty<5\varepsilon$. There is a point of $E$
within $\varepsilon$ of $z$, and the segment joining it to $p$ crosses
$\partial E$ inside the ball of radius $6\varepsilon$.
The target $S$ in \eqref{eq:full-target} is convex because the cone $C$ is
convex and normalization, the half-space $\Del\geq0$ and linear maps preserve
convexity. The approximating set $E$ need not be convex.

\begin{proof}[Proof of Theorem~\ref{thm:approximation}]
Remove the identically zero input polynomials from a description of $E$
and normalize each remaining polynomial separately. Every point of
$\partial E$ is a zero of at least one remaining polynomial. Indeed,
where none vanishes all input signs, and hence membership in the Boolean
formula, are locally constant. If no nonzero input remains, the frontier
is empty, which will already contradict boundary transfer.

On $[-2,2]^2$, each normalized polynomial is $L_D$-Lipschitz for the maximum norm:
the sum of the absolute partial derivatives of each monomial is bounded
by $D2^{D-1}$, and there are at most $N$ monomials. Suppose
$d_H(E,S)<\eta_{s,D}$. For the point $z$ in
\eqref{eq:polynomial-margin}, boundary transfer supplies
$w\in\partial E$ with $\|w-z\|_\infty<6\eta_{s,D}<1$.
Both points and their segment lie in $[-2,2]^2$. Choose an input $P_i$
vanishing at $w$. Then
\[
 \frac{\xi_{s,D}^{\,D}}{2}\leq |P_i(z)|
 \leq L_D\|z-w\|_\infty
 <6L_D\eta_{s,D}=\frac{3\xi_{s,D}^{\,D}}{64},
\]
a contradiction. Hence $d_H(E,S)\geq\eta_{s,D}$.

To obtain \eqref{eq:complexity-floor}, put $R=R_m$. By definition,
\[
 -\log\eta_{s,D}=D\theta_DR(m+1)^2+\log(128L_D).
\]
Since $1\leq D\leq N\leq m$, we have $\theta_D\leq512\cdot59m\leq32768m$
and $\log(128L_D)\leq7+N+2D\leq10N\leq10m$. As $R\geq1$, this gives
\[
 -\log\eta_{s,D}\leq32768m^2R(m+1)^2+10m\leq65536\,m^2R(m+1)^2.
\]
Next, $D+1\leq m+1$ and $N+1\leq m+1$ give
$\log\kappa_D\leq48+8\log(m+1)$, and the first estimate before
\eqref{eq:scale-log}, at $j=m$, gives
\[
 \log R\leq m\bigl(\log\kappa_D+2\log(m+1)\bigr)\leq48m+10m\log(m+1).
\]
Since $m\geq1$ and $\log(m+2)\geq1$, the terms $16$, $2\log m$,
$48m$, $10m\log(m+1)$ and $2\log(m+1)$ are at most $16$, $2$, $48$, $10$
and $2$ times $m\log(m+2)$, respectively, and
\begin{align*}
 \log\bigl(65536\,m^2R(m+1)^2\bigr)
 &\leq16+2\log m+48m+10m\log(m+1)+2\log(m+1)\\
 &\leq78\,m\log(m+2)\leq c(m).
\end{align*}
Consequently $-\log\eta_{s,D}\leq\exp(c(m))$, that is,
$\eta_{s,D}\geq\exp(-\exp(c(m)))$, proving \eqref{eq:complexity-floor}.
If $d_H(E,S)\leq\varepsilon\leq e^{-1}$, then
$\exp(-\exp(c(m)))\leq\varepsilon$ gives $\log(1/\varepsilon)\leq\exp(c(m))$,
and $\log(1/\varepsilon)\geq1>0$; taking logarithms once more proves
\eqref{eq:complexity-budget}. For $d\leq1$ we have $D=1$, $N=4$ and
$m=4(s+1)$, which gives \eqref{eq:linear-budget}.

For the full projection $Q$, compactness and convexity follow from the
base $\Bfull$ of $C$. Every selected point $z=(x,y)$ has $y>0$.
Near such a point, $S=Q\cap\{y\geq0\}$ and $Q$ coincide, so
$z\in\partial S$ implies $z\in\partial Q$. The same polynomial-value
bound and boundary transfer therefore apply to $Q$. The selected points
still lie in $[0,1]^2$, so the identical Lipschitz estimate suffices even
though $Q$ contains negative deficits. This proves all the stated lower
bounds for $Q$ without changing the constants.
\end{proof}

\begin{remark}\label{rem:frontier-equation}
The proof uses the Boolean description of $E$ only through one fact:
every frontier point of $E$ is a zero of one of at most $s$ nonzero
polynomials of degree at most $D$. In particular, suppose the entire
frontier of a nonempty compact set $E\subseteq\R^2$ lies in the zero set
of a single nonzero polynomial of total degree at most $D_0$, where
$D_0\geq1$. Taking $s=1$ and $D=D_0$ gives
\[
 d_H(E,S)\geq\eta_{1,D_0}\geq\exp\bigl(-\exp(c(2(D_0+1)^2))\bigr),
\]
and the same for $Q$. Since $c$ is increasing, the same floor holds with
$2(D_0+1)^2$ replaced by any larger integer; for instance, if the degree
plus one of that polynomial is at most an integer $\beta\geq2$, the floor
$\exp(-\exp(c(2\beta^2)))$ applies. One can apply this to the product of
the nonzero inputs of a description, with $D_0=\max(1,sd)$; for $s,d\geq1$
it gives nothing better than Theorem~\ref{thm:approximation}, because
$2(sd+1)^2\geq(s+1)(d+1)^2$.
\end{remark}

\subsection*{An outer polygon with quadratic accuracy}

\begin{proof}[Proof of Proposition~\ref{prop:polygon-upper}]
The argument applies to every nonempty compact convex subset of $[0,1]^2$,
including sets with empty interior. Put $\delta=1/q$ and take a grid of
spacing $\delta$ on each side of $[-3,3]^2$, including the corners.
There are $4(6q+1)=24q+4$ indices, with corner repetitions allowed.
Every point on this square's boundary is within Euclidean distance
$\delta$ of a grid point.

For each grid point $g$, choose a Euclidean nearest point $p_g\in S$.
Convexity gives
$\langle g-p_g,z-p_g\rangle\leq0$ for every $z\in S$.
Let $E$ be the intersection of these supporting half-planes, so $S\subseteq E$.
We prove the distance estimate before asserting boundedness of $E$.

Fix $w_0\in E$, choose a Euclidean nearest point $p\in S$, and put
$u=w_0-p$, $\rho=\|u\|_2$. If $\rho=0$ there is nothing to prove.
Otherwise follow the ray $p+tu$, $t>0$, to the boundary of the outer
square, at $w=p+tu$. Since $\|p\|_\infty\leq1$ and
$\|w\|_\infty=3$, we have $t\rho\geq2$.
Choose $g$ with $\|g-w\|_2\leq\delta$, and put
$k=g-w$, $v=p_g-p$. Nearest-point support at $p$ and membership in $E$ give
\[
 \langle u,v\rangle\leq0,\qquad
 \langle tu+k-v,u-v\rangle\leq0.
\]
Expanding the latter expression, using Cauchy--Schwarz, and completing
the square in $\|v\|_2$ yield
\begin{align*}
 0&\geq t\rho^2+\langle k,u\rangle-(t+1)\langle u,v\rangle
          +\|v\|_2^2-\langle k,v\rangle\\
  &\geq t\rho^2-\delta\rho-\delta^2/4.
\end{align*}
Because $t\rho\geq2$ and $\delta\leq1$, this implies
$\rho\leq\delta^2/4\leq\delta^2$.
Thus every point of $E$ is within maximum-norm distance $\delta^2$ of $S$.
The set $E$ is consequently bounded, and it is closed and convex by its
definition. It is nonempty and compact, and $d_H(E,S)\leq\delta^2$.

Each half-plane uses one affine-linear polynomial. Expressing their
conjunction with union and complement uses these atoms and one constant
zero atom for the initial universal set, for a total of at most $24q+5$.
The supporting coefficients are real; no rationality is asserted.
\end{proof}

\subsection*{Combining the supports into one polynomial}

\begin{proof}[Proof of Proposition~\ref{prop:single-polynomial-upper}]
First let $K$ be any nonempty compact convex subset of $[-1,1]^2$.
Use the same outer-square grid and supporting points as above, and write
$n_q=24q+4$ and
\[
 \ell_i(z)=\langle g_i-p_i,z-p_i\rangle,\qquad
 \vartheta_i(z)=1+\ell_i(z)/16.
\]
For $z\in K$, every coordinate of $g_i-p_i$ has absolute value at most
four and every coordinate of $z-p_i$ has absolute value at most two.
Consequently $-16\leq\ell_i(z)\leq0$, so $0\leq\vartheta_i(z)\leq1$.

Define the dyadic Chebyshev polynomials by
$\tau_0(t)=t$ and $\tau_{j+1}(t)=2\tau_j(t)^2-1$.
Induction gives degree at most $2^j$, $|\tau_j(t)|\leq1$ on $[-1,1]$, and
\[
 \tau_j(t)\geq1+4^j(t-1)\quad(t\geq1),\qquad
 \tau_j(t)\geq2^{2^j}\quad(t\geq2).
\]
Also $\tau_{i+j}=\tau_j\circ\tau_i$.
Choose
\[
 r_1=\lfloor\log_2(8q)\rfloor+1,\qquad
 r_2=\left\lfloor\log_2\bigl(\lfloor\log_2n_q\rfloor+1\bigr)\right\rfloor+1
\]
and set
\[
 P(z)=\sum_{i=1}^{n_q}\tau_{r_1+r_2}(\vartheta_i(z))^2-n_q,\qquad E=\{P\leq0\}.
\]
Then $K\subseteq E$. Moreover,
$2^{r_1}\leq16q$ and $2^{r_2}\leq2(\lfloor\log_2n_q\rfloor+1)$, so
$\deg P\leq2^{r_1+r_2+1}\leq D_q$.

If $\ell_i(z)>1/(4q^2)$, then $\vartheta_i(z)>1+1/(64q^2)$.
Since $2^{r_1}>8q$, the first growth bound gives $\tau_{r_1}(\vartheta_i(z))\geq2$.
The second gives $\tau_{r_1+r_2}(\vartheta_i(z))\geq2^{2^{r_2}}>n_q$.
That squared summand alone exceeds $n_q$, contradicting $z\in E$.
Thus every point of $E$ satisfies all the supporting inequalities with
additive slack at most $1/(4q^2)$.

The nearest-point calculation in the preceding proof tolerates this slack.
With $\delta=1/q$ it gives
$\rho\leq\delta^2/4+1/(4q^2)\leq1/q^2$.
Hence $E$ is bounded and is within maximum-norm distance $1/q^2$ of $K$.
It is closed because $P$ is continuous, so it is compact. Since $S\subseteq[0,1]^2$, this proves the
claim for $S$. No assumption that $K$ has interior was used.

For the full projection $Q$, Shannon nonnegativity and the bound of every
mutual or conditional mutual information by total entropy give
$0\leq J/4\leq1$ and $-3\leq\Del\leq1$.
Apply the preceding construction to $Q/3\subseteq[-1,1]^2$ and replace
the resulting polynomial $P(z)$ by $P(z/3)$. Linear substitution does
not increase total degree. Rescaling the compact outer set multiplies
the Hausdorff error by three. Finally, $P\leq0$ is the complement of
the single positivity atom $P>0$, proving the literal format bound.

For the full base, use the full Cartesian grid of spacing $1/(15q)$
in $[-3,3]^{15}$, with $n_q=(90q+1)^{15}$ points in place of $24q+4$. Coordinatewise rounding
gives Euclidean error at most $\sqrt{15}/(15q)\leq1/q$.
The preceding nearest-support calculation holds in every Euclidean
dimension, with the same slack estimate. For any nonempty compact convex
$K\subseteq[-1,1]^{15}$, its supports satisfy $-120\leq\ell_i\leq0$ on $K$.
Replace $\vartheta_i$ by $1+\ell_i/128$ and take
$r_1=\lfloor\log_2(16q)\rfloor+1$, with the same definition of $r_2$.
The resulting polynomial has degree at most $D^{(15)}_q$.
If $\ell_i>1/(2q^2)$, then $\vartheta_i>1+1/(256q^2)$, and the two amplification
steps again give $\tau_{r_1+r_2}(\vartheta_i)>n_q$. Thus the supporting slack on $E$ is
at most $1/(2q^2)$, and the distance bound is
$\rho\leq1/(4q^2)+1/(2q^2)\leq1/q^2$.
Closedness, boundedness and containment prove compactness and the
Hausdorff estimate as above. Finally, $\Bfull$ is nonempty, compact
and convex; Shannon monotonicity places every coordinate in $[0,1]$.
This proves the full-base claim despite its empty ambient interior.
\end{proof}

\subsection*{A corner obstruction for one inequality}

\begin{proof}[Proof of Proposition~\ref{prop:one-polynomial-outer-lower}]
Put $\zeta_d=1/(4\cdot256^d)$. Call the set of $(x,y)$ with $x,y\geq0$ and $x+y\leq1$ the positive
unit triangle. We first prove that every plane polynomial of degree at
most $d$ that is nonpositive on the positive unit triangle is also
nonpositive at some point $(x,y)\in[-1/4,1/4]^2$ with
$\min(x,y)\leq-\zeta_d$; we say that it accepts this point.
The key is a finite specialization of arguments of Sherstov on
geometric grids and on conjunctions of two sign conditions~\cite{Sherstov}.
We give the certificate and the constants explicitly.

Let $t_j=256^j$ for $j=0,\ldots,d$, set $X=\{\pm t_j:0\leq j\leq d\}$,
and define
\[
 \chi(t)=\prod_{j=0}^d(t-t_j)(t+t_j),\qquad
 \varrho(t)=\prod_{k=0}^{d-1}(t-16\cdot256^k),\qquad
 \psi(t)=\frac{\varrho(t)}{\chi'(t)}\quad(t\in X).
\]
For every univariate polynomial $u$ of degree at most $d$,
Lagrange interpolation applied to $\varrho u$ gives
\begin{equation}\label{eq:grid-annihilation}
 \sum_{t\in X}\psi(t)u(t)=0.
\end{equation}
Indeed, the sum is the coefficient of degree $2d+1$ in $\varrho u$, whose
degree is at most $2d$. At $t_j$, the numerator and denominator of
$\psi$ have the same sign $(-1)^{d-j}$. Since $\chi$ is even,
\[
 \psi(t_j)>0,\qquad
 \frac{\psi(t_j)}{|\psi(-t_j)|}
 =\prod_{k=0}^{d-1}
   \frac{|t_j-16\cdot256^k|}{t_j+16\cdot256^k}\geq\frac12.
\]
To see the last bound, write each factor as $(1-\theta)/(1+\theta)$, with
$\theta$ the smaller of the ratio $t_j/(16\cdot256^k)$ and its reciprocal.
On each side of $j$, these numbers form an initial segment of
$(1/16)256^{-i}$, $i\geq0$. Their combined sum is at most $1/4$.
Now use $(1-\theta)/(1+\theta)\geq1-2\theta$ and the finite-product inequality
$\prod(1-\theta_i)\geq1-\sum\theta_i$ for $0\leq\theta_i\leq1$.
Empty products cover $d=0$. Consequently no degree-at-most-$d$
polynomial $u$ can satisfy
\begin{equation}\label{eq:grid-dominance}
 u(x)>2|u(-x)|\qquad(x\in X,\ x>0):
\end{equation}
every paired summand in~\eqref{eq:grid-annihilation} would be positive.

Suppose a polynomial $f(x,y)$ of degree at most $d$ were negative on
the positive-positive part of $X\times X$ and positive on its other
three sign quadrants. Put $\sigma(y)=-\operatorname{sgn}(y)$ and form the
positive matrices, indexed by $y\in X$ and positive $x\in X$,
\[
 \Lambda_{y,x}=f(-x,y),\qquad \Lambda'_{y,x}=\sigma(y)f(x,y).
\]
There is no nonzero nonnegative pair of vectors $u,v$ satisfying
$\Lambda u\leq2\Lambda'v$ and $\Lambda'v\leq2\Lambda u$. Otherwise both vectors are nonzero, and
the degree-at-most-$d$ polynomials
\[
 q(y)=\sum_xu_xf(-x,y)>0,\qquad p(y)=-\sum_xv_xf(x,y)
\]
satisfy $q(y)/2\leq\operatorname{sgn}(y)p(y)\leq2q(y)$ on $X$.
For $\upsilon(y)=q(y)+q(-y)+(4/5)(p(y)-p(-y))$ and positive $y$, this gives
\[
 \upsilon(y)\geq\tfrac75(q(y)+q(-y)),\qquad
 |\upsilon(-y)|\leq\tfrac35(q(y)+q(-y)).
\]
Thus $\upsilon$ satisfies~\eqref{eq:grid-dominance}, a contradiction.

The finite nonnegative alternative now gives nonnegative row weights
$w,z$ with
\[
 w^{\mathsf T}\Lambda+z^{\mathsf T}\Lambda'>2(z^{\mathsf T}\Lambda+w^{\mathsf T}\Lambda')
\]
in every column. For completeness, separate the compact convex hull
of the columns of the block matrix
$\left(\begin{smallmatrix}\Lambda&-2\Lambda'\\-2\Lambda&\Lambda'\end{smallmatrix}\right)$
from the negative orthant. The absence of a nonzero nonnegative
solution makes these sets disjoint; separation supplies nonnegative
weights strictly positive on every column. Add the two resulting
column inequalities.
The polynomial
\[
 \phi(x)=\sum_{y\in X}\bigl(w_yf(-x,y)+z_y\sigma(y)f(x,y)\bigr)
\]
therefore satisfies
\[
 \phi(x)>2\sum_y\bigl(z_yf(-x,y)+w_y\sigma(y)f(x,y)\bigr)
       \geq2|\phi(-x)|\qquad(x\in X,\ x>0).
\]
For the last inequality, the two terms in each summand defining
$\phi(-x)$ have sign $\sigma(y)$; then apply the triangle inequality.
Its degree is at most $d$, so~\eqref{eq:grid-dominance} gives another
contradiction. This proves the grid obstruction.

Rescale $X$ by $\zeta_d$; all node magnitudes now lie between $\zeta_d$
and $1/4$. If a polynomial nonpositive on the positive triangle
accepted no point in the other three grid quadrants, it would be
strictly positive at their finitely many points. Subtract a positive
constant smaller than those values. The result has degree at most $d$
and the forbidden strict sign pattern. This proves the scalar claim.

For $i=1,2,3$ let $v_i\in\R^{15}$ be the vector whose coordinate at a
subset $I$ is one if $i\in I$ and zero otherwise. It is $1/\log2$ times
the entropy vector of the law in which the $i$-th variable is a fair bit
and the others are constant, so $v_i\in C$ and $T(v_i)=1$. The affine map
\[
 \Theta(x,y)=xv_1+yv_2+(1-x-y)v_3
\]
takes the positive unit triangle into $\Bfull$. The coordinates of
$\Theta(x,y)$ at the singletons $\{1\}$ and $\{2\}$ are $x$ and $y$, while
those two coordinates are nonnegative throughout the base. Composing $P$ with $\Theta$ does not increase the degree.
The scalar claim supplies an accepted point whose image lies at distance
at least $\zeta_d$ from every point of the base, proving the outer floor.

For the convex version, suppose $d_H(E,\Bfull)<\rho=\zeta_d/4$.
Choose $w_i\in E$ with $\|w_i-v_i\|_\infty<\rho$, and replace $v_i$
by $w_i$ in the affine map to obtain $\Theta_w$. By convexity, $E$ contains the
image of the positive triangle. Apply the scalar claim to $P\circ\Theta_w$; at its
witness, $|x|,|y|\leq1/4$, and
\[
 \|\Theta_w(x,y)-\Theta(x,y)\|_\infty
 \leq (|x|+|y|+|1-x-y|)\rho\leq2\rho.
\]
Closeness of the accepted point to the base would place $\Theta(x,y)$
at distance less than $3\rho<\zeta_d$, a contradiction.
Finally, $\log16\leq4$ and $\log256\leq8$ imply
$\zeta_d/4\geq\exp(-8(d+1))$. Both exponential floors follow, and
taking logarithms gives the stated inverse bounds.
\end{proof}
\section{Auxiliary variables and the full entropy base}\label{sec:templates}

An algebraic approximation may describe entropy indirectly, using auxiliary
real variables. We now allow these variables and retain a uniform error
floor. Recall the full base $\Bfull$ of \eqref{eq:target}, write
\[
 \Pi(h)=(J(h)/4,\Del(h)),
\]
so that $Q=\Pi(\Bfull)$, and recall that $\Bfull$ has no restriction on the
sign of the deficit. All distances in this section use the maximum norm,
and $c(m)=1000\,m\log(m+2)$ as in Theorem~\ref{thm:approximation}.

\begin{theorem}\label{thm:template-gap}
Let $\Phi(z,\zeta)$ be a fixed finite first-order formula with integer-polynomial
sign conditions, two free output coordinates $z$, real parameters $\zeta$, and
any finite real quantifier alternation. Eliminate the quantifiers of
$\Phi$, keeping $z$ and $\zeta$ free, by the procedure of the formal
development, the function
\nolinkurl{Entropy.QuantifiedPolynomialSyntax.eliminate}; the proof
recalls how it works. Let $s_\Phi$ be the number of atomic occurrences in the
resulting quantifier-free formula, and let $d_\Phi$ be the largest
syntactic degree of its polynomials, where the syntactic degree of a
polynomial expression is computed from the expression and bounds the
degree of the polynomial. In the formal development these are
\nolinkurl{DiscreteEntropy.Template.atomBudget} and
\nolinkurl{DiscreteEntropy.Template.outputDegree}. Put
\[
 m_\Phi=(s_\Phi+1)\bigl(\max(1,d_\Phi)+1\bigr)^2.
\]
Every parameter value $\zeta$ for which $E_\zeta=\{z:\Phi(z,\zeta)\}$ is
nonempty and compact satisfies
\[
 d_H(E_\zeta,Q)\geq\exp\bigl(-\exp(c(m_\Phi))\bigr).
\]
Consequently, if $0<\varepsilon\leq e^{-1}$ and $d_H(E_\zeta,Q)\leq\varepsilon$,
then $\log\log(1/\varepsilon)\leq c(m_\Phi)$.
For a formula $\Psi(h,\zeta)$ with fifteen free output coordinates, an algorithm
constructs a formula $\operatorname{Image}(\Psi)$ such that every nonempty
compact $E_\zeta=\{h:\Psi(h,\zeta)\}$ satisfies
\[
 d_H(E_\zeta,\Bfull)\geq\frac1{16}
       \exp\bigl(-\exp(c(m_{\operatorname{Image}(\Psi)}))\bigr).
\]
Consequently, if $\varepsilon>0$, $16\varepsilon\leq e^{-1}$ and
$d_H(E_\zeta,\Bfull)\leq\varepsilon$, then
$\log\log(1/(16\varepsilon))\leq c(m_{\operatorname{Image}(\Psi)})$.
The constants precede all real parameter choices. Only the output sets
must be compact; quantified fibres may be unbounded.
\end{theorem}

The numbers $s_\Phi$ and $d_\Phi$ depend on the elimination procedure, and
the theorem does not give a closed formula for them; for the templates of
Theorem~\ref{thm:lifted-format} they are bounded by explicit functions.
The proof uses only that the procedure returns one quantifier-free formula
that is valid for all values of the parameters. Any quantifier-elimination
procedure with this property, for instance that of Tarski or of Collins,
gives in the same way a positive floor that depends on $\Phi$ and not on
$\zeta$, with the counts of that procedure in place of $s_\Phi$ and
$d_\Phi$.

\begin{proof}
Apply the real quantifier-elimination procedure of the formal development
(Section~\ref{sec:formal}) to the symbolic formula, keeping both output
coordinates and the parameters free. It is an explicit algorithm on
formulas, proved correct, which eliminates one variable at a time by Sturm
sequences and Tarski queries. Count the
atomic occurrences in its Boolean output and bound the syntactic polynomial
degrees, obtaining natural numbers $s_\Phi,d_\Phi$. Substitution of arbitrary
real parameter values cannot increase either budget. Boolean constants can
be represented using the zero polynomial, including at degenerate parameter
values. Theorem~\ref{thm:approximation} for the full projection $Q$, with
$s=s_\Phi$ and $d=d_\Phi$, therefore gives the floor
$\exp(-\exp(c(m_\Phi)))$. This uses the output of the algorithm, without
assuming a complexity bound for quantifier elimination. If
$d_H(E_\zeta,Q)\leq\varepsilon\leq e^{-1}$, then
$\log(1/\varepsilon)\leq\exp(c(m_\Phi))$ and $\log(1/\varepsilon)\geq1$;
taking logarithms once more gives the inverse bound.

For the full base, form the literal image formula
\[
 \exists h\in\R^{15}:\quad
       \Psi(h,\zeta)\ \wedge\ z_1=\sum_i \gamma_{1i}h_i
                     \ \wedge\ z_2=\sum_i \gamma_{2i}h_i.
\]
Treat the thirty matrix entries $\gamma_{ji}$ as additional parameters, then
specialize them to the coefficients of $\Pi$. The resulting output set is exactly
$\Pi(E_\zeta)$. An entropy coordinate has norm at most one; mutual information
has norm at most three and conditional mutual information at most four.
Thus $J$ has norm at most sixteen and $\Del$ at most fourteen. In particular,
$\|\Pi(h)-\Pi(h')\|_\infty\leq16\|h-h'\|_\infty$. Taking nearest points in the
two nonempty compact sets gives
\[
 d_H(\Pi(E_\zeta),Q)\leq16\,d_H(E_\zeta,\Bfull).
\]
Apply the first assertion to the image formula. For the inverse bound,
$d_H(E_\zeta,\Bfull)\leq\varepsilon$ gives
$\exp(-\exp(c(m_{\operatorname{Image}(\Psi)})))\leq16\varepsilon\leq e^{-1}$,
and we argue as before with $16\varepsilon$ in place of $\varepsilon$.
\end{proof}

For an input-format bound, Boolean-expression length should not be an extra
resource. A universal template removes this dependence as well.

\begin{theorem}\label{thm:lifted-format}
Let $m_2,m_{15}:\N^3\to\N$ be the explicit arithmetic
functions in \eqref{eq:lifted-costs} below.
Fix $s,d,k\geq0$ and let $n\in\{2,15\}$. Suppose
$E\subseteq\R^n$ is nonempty and compact and has a description
\[
 E=\{z:\exists y\in\R^k,\quad
       F(\operatorname{sign}P_1(y,z),\ldots,
         \operatorname{sign}P_s(y,z))=\mathrm{true}\},
\]
where the $P_i$ are real polynomials of total degree at most $d$ and
$F:\{-1,0,1\}^s\to\{\mathrm{false},\mathrm{true}\}$ is arbitrary. Then
\[
 \begin{aligned}
 n=2&:\quad d_H(E,Q)\geq\exp\bigl(-\exp(c(m_2(s,d,k)))\bigr),\\
 n=15&:\quad d_H(E,\Bfull)\geq\tfrac1{16}
                         \exp\bigl(-\exp(c(m_{15}(s,d,k)))\bigr).
 \end{aligned}
\]
Consequently an error at most $\varepsilon$ with $0<\varepsilon\leq e^{-1}$
requires $\log\log(1/\varepsilon)\leq c(m_2(s,d,k))$ in the plane case. In the
base case, an error at most $\varepsilon>0$ with $16\varepsilon\leq e^{-1}$
requires $\log\log(1/(16\varepsilon))\leq c(m_{15}(s,d,k))$.
\end{theorem}

\begin{proof}
Put $r=k+n$ and introduce a coefficient parameter $\zeta_{i,\alpha}$ for
each $1\leq i\leq s$ and $\alpha\in\{0,\ldots,d\}^r$. Define
\[
 f_i(x,\zeta)=\sum_{\alpha\in\{0,\ldots,d\}^r}
                   \zeta_{i,\alpha}\prod_{j=1}^r x_j^{\alpha_j}.
\]
Every polynomial of degree at most $d$ is an instance: each exponent of each monomial
in its support is at most $d$, and the extra coefficients are set to zero.
For every sign vector $\sigma\in\{-1,0,1\}^s$, introduce another parameter
$a_\sigma$. A finite ternary decision tree tests the signs of the $f_i$ and
accepts exactly when $a_\sigma>0$ for the resulting sign vector. Choose
$a_\sigma=1$ when $F(\sigma)=\mathrm{true}$ and zero otherwise. This gives
one integer-polynomial formula covering every coefficient choice and every
Boolean sign condition. Quantifying the first $k$ variables constructs a
single template $\mathcal P_{n,s,d,k}$ before any real parameters are chosen.
All finite sums and sign branches are built recursively, including zero
budgets. Theorem~\ref{thm:template-gap} first gives the row budgets
\[
 m_{\mathcal P_{2,s,d,k}},\qquad
 m_{\operatorname{Image}(\mathcal P_{15,s,d,k})}.
\]
We bound these by scalar recurrences, before executing elimination.

For natural arguments define the following functions. Their large constants
keep all zero-polynomial and degree-drop branches within the same bounds:
\begin{align*}
 \phi_{\rm div}(e)&=32(e+1)^2,\qquad
 \phi_{\rm rem}(e)=[64(e+1)^2]^{e+2},\\
 \phi_{\rm root}(e)&=28(e+1)[4\phi_{\rm rem}(e)]^{e+2},\\
 \phi_{\rm crit}(n,e)&=128(ne+1)^2\,8(e+1)[8(ne+1)]^n,\\
 \phi_{\rm exp}(n,e)&=[8(2e+1)]^2[8(2ne+1)]^n,\\
 \phi_{\rm query}(n,e,b)&=1+3^n\bigl(\phi_{\rm root}(4ne)
   [\phi_{\rm crit}(n,e)+\phi_{\rm exp}(n,e)+1]b+3\bigr),\\
 \phi_{\rm elim}(n,e,b)&=1+3^n\bigl(7+2n(8^{\phi_{\rm div}(e)b+2}+1)
   +8^{\phi_{\rm query}(n,e,b)+1}\bigr),\\
 \mathcal F(b)&=\phi_{\rm elim}\bigl(b,b,[8(b+1)]^b\bigr),\\
 \phi_{\rm univ}(r,s,d)&=\bigl(3[8(d+2)]^{r+1}+11\bigr)4^s.
\end{align*}
Write $\mathcal F^{[j]}$ for $j$-fold iteration, with
$\mathcal F^{[0]}(b)=b$. Put
\begin{equation}\label{eq:lifted-costs}
\begin{aligned}
 b_2&=\mathcal F^{[k]}(\phi_{\rm univ}(k+2,s,d)),
 &m_2(s,d,k)&=(b_2+2)^3,\\
 b_{15}&=\mathcal F^{[15]}\bigl(\mathcal F^{[k]}(\phi_{\rm univ}(k+15,s,d))+132\bigr),
 &m_{15}(s,d,k)&=(b_{15}+2)^3.
\end{aligned}
\end{equation}

Here is the size accounting behind these formulas. Give constants and
variables size one, unary constructors size one plus their argument size,
and binary constructors size one plus both argument sizes. A polynomial
power $p^j$ has size $(j+1)(|p|+1)$, and an atomic sign test has size
$1+|p|$. Thus formula size bounds both atomic occurrences and polynomial
degree. A rational coefficient expression of size $b$ compiles to a
polynomial decision tree of weighted size at most $8^b$. Bounded division,
remainder and Sturm queries give the factors $\phi_{\rm div}$,
$\phi_{\rm rem}$, $\phi_{\rm root}$ above. Products in the critical
polynomial and in the $3^n$ Tarski queries give $\phi_{\rm crit}$,
$\phi_{\rm exp}$, $\phi_{\rm query}$; combining the two tail tests and the
root tests gives $\phi_{\rm elim}$.
These bounds retain all branches of the elimination procedure. The proof
that the procedure obeys them is a long but routine induction over its
steps. It is carried out in the formal development and is not reproduced
here.

Specializing a Boolean polynomial formula of size at most $b$ to one
variable gives at most $b$ polynomials of storage degree at most $b$,
each coefficient expression of size at most $[8(b+1)]^b$. Eliminating that
variable therefore gives size at most $\mathcal F(b)$. All these bounds
are monotone in their natural arguments. Induction on the exponent-box
expansion and the ternary sign tree gives size at most $\phi_{\rm univ}(r,s,d)$
before quantification. Iterate $k$ times for the auxiliary variables. In the
base case the two linear graph equations cost at most $132$ additional units,
and the image formula quantifies fifteen further variables. The resulting
size bounds are precisely $b_2,b_{15}$.

It remains to pass from formula size to the row budget. An eliminated
formula of size at most $b$ has size at least one, at most $b$ atomic
occurrences and degree budget at most $b$. Its row budget
$(s_{\rm out}+1)(\max(1,d_{\rm out})+1)^2$ is therefore at most
$(b+1)^3\leq(b+2)^3$. Since $c$ is increasing, the floor
$\exp(-\exp(c(\cdot)))$ of Theorem~\ref{thm:template-gap} decreases as the
row budget increases, so the floors with $m_2$ and $m_{15}$ in place of the
two row budgets above remain valid. The inverse bounds follow exactly as in
the proof of Theorem~\ref{thm:template-gap}, by taking logarithms twice
under the stated positivity conditions.
\end{proof}

The displayed costs use only natural-number arithmetic, exponentiation and
iteration. They are conservative upper bounds on the sizes that the
procedure produces, so the error floors are far from optimal, and no
optimal dependence on the input budgets is asserted. The direct plane
bound of Theorem~\ref{thm:approximation} remains substantially stronger.
The extension shows that a fixed supply of auxiliary variables does not
remove the approximation obstruction.

\subsection*{A direct degree bound for one polynomial}

For a single inequality in the fifteen original coordinates, we can avoid
the elimination recurrence and make the row budget polynomial in the
degree. This also covers nonconvex approximants with neither containment
relation to the entropy base.

\begin{theorem}\label{thm:direct-projection}
Let $d\geq0$ be an integer, put $\nu_d=8(d+7)$ and
$m_{\rm dir}=2\nu_d^{\,65536}$, and let $P\in\R[h_1,\ldots,h_{15}]$
have total degree at most $d$. If $E=\{h:P(h)\leq0\}$ is nonempty and
compact, then
\begin{equation}\label{eq:direct-base-floor}
 d_H(E,\Bfull)\geq\frac1{16}
       \exp\bigl(-\exp(c(m_{\rm dir}))\bigr).
\end{equation}
Consequently, if $d_H(E,\Bfull)\leq\varepsilon$, where
$\varepsilon>0$ and $16\varepsilon\leq e^{-1}$, then
\begin{equation}\label{eq:direct-base-budget}
 \log\log(1/(16\varepsilon))\leq c(m_{\rm dir})
 =2000\,\nu_d^{\,65536}\log\bigl(2\nu_d^{\,65536}+2\bigr).
\end{equation}
Coefficients are arbitrary reals. No convexity, containment or nonempty
interior is assumed.
\end{theorem}

\begin{proof}
We first control one coordinate projection. Suppose $O\subseteq\mathbb
R^{n+1}$ is open with compact closure and a nonzero polynomial of total
degree at most $e$ vanishes on $\partial O$. Replace it by its squarefree
part $g$, preserving its zero set and not increasing its degree. Write
$g(x,y)=g_x(y)$, with coefficients in $\R[x_1,\ldots,x_n]$,
and let $\pi(x,y)=x$.

Every nonempty vertical fibre $O_x$ contains a zero of $\partial_yg$.
Indeed, if $g_x$ is nonzero somewhere in $O_x$, maximize $g_x^2$ on
the compact closure of that fibre. Its positive maximum is attained
inside the fibre, since $g$ vanishes on its frontier. Differentiation
then gives $\partial_yg=0$. If $g_x$ vanishes throughout the fibre, its
derivative is zero there. Thus the compact set
$K=\overline O\cap\{\partial_yg=0\}$ projects onto a set containing
$\overline{\pi(O)}$. For $x\in\partial\pi(O)$ choose a lift in $K$.
Since $\pi(O)$ is open, that lift lies on $\partial O$, so both $g$
and $\partial_yg$ vanish there.

If $g$ has positive $y$-degree, take the resultant
$\operatorname{res}(x)=\operatorname{Res}_y(g,\partial_yg)$. Squarefreeness
survives passage to the fraction field of the coefficient ring, so
characteristic zero implies $\operatorname{res}\ne0$. The Sylvester
B\'ezout identity shows that $\operatorname{res}$ vanishes at every
projected frontier point, including specializations where the degree
drops. Its determinant has at most $2e$ rows, each entry of degree at
most $e$, so $\deg\operatorname{res}\leq2e^2$. If $g$ has $y$-degree zero,
use its constant coefficient. In both cases we obtain a nonzero frontier
polynomial of degree at most $4(e+1)^2$.
Projections preserve openness and boundedness. Iterating $k$ times gives
a frontier equation of degree $e_k$ with
\[
 e_k+1\leq[8(e+1)]^{2^k}.
\]
The same equation covers the frontier of the closure of the projected
open set, since $\partial\overline W\subseteq\partial W$ for every open $W$.

Now fix $\eta>0$. Choose $\rho$ so that $E$ lies strictly inside
$\{w:\sum_i w_i^2<\rho\}$. On the compact part of the closed ball at
maximum-norm distance at least $\eta$ from $E$, the polynomial $P$ has
a positive minimum, if that part is nonempty. Hence some
$0<\delta\leq\eta$ makes
\[
 P(w)<\delta,\quad\sum_iw_i^2<\rho
 \quad\Longrightarrow\quad \operatorname{dist}_\infty(w,E)<\eta.
\]
In seventeen coordinates consider the bounded open set
\[
 O_\delta=\{(w,z):P(w)<\delta,\ \textstyle\sum_iw_i^2<\rho,
                  \ |z_j-\Pi_j(w)|<\delta\ (j=1,2)\}.
\]
It contains the graph of $\Pi$ over $E$. The product of its four strict
polynomial inequalities is nonzero, has degree at most $d+6$, and
vanishes on its frontier. Nonvanishing follows by evaluating at any
point of $O_\delta$, where every factor is strictly negative.
Project away the fifteen $w$ coordinates and take the closure, obtaining
a nonempty compact plane set $F_\delta$. The projection argument, with
$e=d+6$ and $k=15$, gives a nonzero polynomial vanishing on
$\partial F_\delta$ whose degree plus one is at most
\[
 \beta_d=[8(d+7)]^{32768}=\nu_d^{\,32768}.
\]
Since $\beta_d\geq2$ and $2\beta_d^2=m_{\rm dir}$,
Remark~\ref{rem:frontier-equation} gives
\[
 \exp\bigl(-\exp(c(m_{\rm dir}))\bigr)\leq d_H(F_\delta,Q).
\]
That argument uses only a nonzero frontier equation, not a membership
description for $F_\delta$. On the other hand, the $16$-Lipschitz bound
for $\Pi$ and the graph slack imply
\[
 d_H(F_\delta,\Pi(E))\leq17\eta,\qquad
 d_H(F_\delta,Q)\leq17\eta+16d_H(E,\Bfull).
\]
Let $\eta$ tend to zero. This proves \eqref{eq:direct-base-floor}.
Under the stated conditions, \eqref{eq:direct-base-floor} gives
$\exp(-\exp(c(m_{\rm dir})))\leq16\varepsilon\leq e^{-1}$, and taking
logarithms twice gives \eqref{eq:direct-base-budget}.
\end{proof}

The row budget $m_{\rm dir}$ is an explicit polynomial in the degree and
involves no elimination recurrence. The necessary degree it implies is
still much weaker than the logarithmic necessary degree in
Proposition~\ref{prop:one-polynomial-outer-lower}, whose
outer or convex hypotheses are essential to that argument. The remaining
gap to the degree upper bound is substantial.
\section{Formalization}\label{sec:formal}

The main results of this paper are formalized in Lean~4 with Mathlib. The
project is at \leanrepo. This section records how the formal objects are
defined, which declaration corresponds to which result, and where the
formal proofs differ from the written ones.

\subsection*{The formal objects}

A finite law on a type is a probability mass function with finite support
(\nolinkurl{FiniteLaw}), and entropy is computed with the natural
logarithm. For a finite law of four variables with values in $\N$, the
vector of the joint entropies of the fifteen nonempty sets of variables is
\texttt{encode15 (entropyProfile p)}. The cone $C$ is
\nolinkurl{AlmostEntropicCone}, the closure in $\R^{15}$ of the set of
these vectors. Four random variables with finitely many values can be
relabelled to take values in $\N$, so this is the set $C_4$ of the
introduction. For general $n$ the cone $C_n\subseteq\R^{2^n-1}$ is
\texttt{AllOrders.Cone n}.

A subset of $\R^n$ is semialgebraic, \nolinkurl{Entropy.IsSemialgebraic},
if it belongs to the smallest family of sets that contains $\{p>0\}$ and
$\{p=0\}$ for every real polynomial $p$ and is closed under finite unions,
finite intersections and complements. The functionals $\Del$, $J$, $M$ and
$T$ are \nolinkurl{deficit}, \nolinkurl{GMMCone.error},
\nolinkurl{GMMCone.principal} and \nolinkurl{GMMCone.total}, and
$e_1,\dots,e_4$ are \nolinkurl{Stability.errorAt}, in the order of the
introduction. The modulus $\omega(\varepsilon)$ is
\nolinkurl{Stability.modulus}, the supremum of the set
\nolinkurl{Stability.ratios} of the ratios in \eqref{eq:modulus}. In Lean
the supremum of an empty or unbounded set of real numbers is zero by
convention. The upper bound of Theorem~\ref{thm:stability} is therefore
also proved for every element of that set
(\nolinkurl{Stability.ratios_logarithmic_upper}), and the formal lower
bounds are derived from an explicit element together with an upper bound
for all elements (\nolinkurl{Stability.ratios_upper}).

The targets of Section~\ref{sec:approximation} are
\nolinkurl{GMMCone.fullNormalized} for $\Bfull$,
\nolinkurl{GMMCone.fullProjection} for $Q$ and
\nolinkurl{GMMCone.projection} for $S$, and distances are Hausdorff
distances for the maximum norm. A set has format $(s,d)$,
\nolinkurl{Approximation.HasFormat}, if it is defined by a Boolean
combination of sign conditions on at most $s$ distinct real polynomials of
total degree at most $d$. The descriptions with auxiliary variables and
the quantified templates of Section~\ref{sec:templates} are
\nolinkurl{Template.HasLiftedFormat} and
\nolinkurl{Entropy.QuantifiedPolynomialSyntax}.
The type \nolinkurl{FiniteLaw} is in the namespace
\nolinkurl{Foundations.Entropy}, names that begin with \texttt{Entropy.}
are in the namespace \texttt{Entropy}, and all other names in this
section are in the namespace \nolinkurl{DiscreteEntropy}.

\subsection*{The results}

Tables~\ref{tab:lean-cone} and~\ref{tab:lean-approx} list the
declarations. Each declaration is proved from the definitions above, with
no hypothesis beyond those in its statement. Each inverse bound in
Theorems~\ref{thm:approximation}, \ref{thm:template-gap},
\ref{thm:lifted-format} and~\ref{thm:direct-projection} and in
Proposition~\ref{prop:one-polynomial-outer-lower} is a separate
declaration next to the one listed; its name ends in \texttt{complexity}
or \texttt{complexity\_lower}. The bound \eqref{eq:linear-budget} is the
case $d\leq1$ of \eqref{eq:complexity-budget} and has no declaration of
its own. The floors $\exp(-8(d+1))$ of
Proposition~\ref{prop:one-polynomial-outer-lower} are the two declarations
in the namespace \nolinkurl{Approximation.Corner.SignGrid} whose names end
in \texttt{exponential\_gap}. Proposition~\ref{prop:conditional} is
conditional in the paper and in Lean: its hypothesis is the proposition
\nolinkurl{InducedMatching.Supplier}, which asserts that the graphs exist
for every large $N$, and the formal theorems take it as an explicit
assumption.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{0.26\textwidth}>{\raggedright\arraybackslash}p{0.70\textwidth}@{}}
\toprule
Result & Lean declaration\\
\midrule
Theorem~\ref{thm:cone} & \nolinkurl{almostEntropicCone_not_semialgebraic}\\
Corollary~\ref{cor:all-orders} & \nolinkurl{AllOrders.not_semialgebraic},
 \nolinkurl{AllOrders.not_polyhedral},
 \nolinkurl{AllOrders.restriction_image}\\
Theorem~\ref{thm:main} & \nolinkurl{RSPaperStatements.manuscript_main_pos}\\
Proposition~\ref{prop:table} & \nolinkurl{RSPalette.profile_eq_expected},
 \nolinkurl{InducedMatching.scores}\\
Lemma~\ref{lem:witness-law} & \nolinkurl{InducedMatching.witness_law}\\
Lemma~\ref{lem:localized} & \nolinkurl{LocalizedSphere.exists_resources},
 \nolinkurl{LocalizedSphere.exists_total_resources}\\
Lemma~\ref{lem:upper} & \nolinkurl{GMMCone.logarithmic_upper},
 \nolinkurl{GMMCone.deficit_nonpos_of_error_zero}\\
Proposition~\ref{prop:dyadic} &
 \nolinkurl{Stability.uniform_error_logarithmic_upper}\\
Corollary~\ref{cor:local} & \nolinkurl{GMMCone.local_not_semialgebraic},
 \nolinkurl{LocalExamples.independent_local},
 \nolinkurl{LocalExamples.common_local}\\
Corollary~\ref{cor:representations} & \nolinkurl{AllOrders.bipolar},
 \nolinkurl{AllOrders.dual_not_semialgebraic},
 \nolinkurl{AllOrders.no_semialgebraic_lifts},
 \nolinkurl{AllOrders.no_finite_LMI_representation}\\
Corollary~\ref{cor:growth} &
 \nolinkurl{Growth.cone_defines_exponential_growth},
 \nolinkurl{Growth.all_orders_not_definable},
 \nolinkurl{Growth.dual_not_definable},
 \nolinkurl{Growth.no_definable_lifts},
 \nolinkurl{Growth.local_not_definable},
 \nolinkurl{Growth.local_no_definable_lifts}\\
Lemma~\ref{lem:padding} & \nolinkurl{Stability.exists_principal_adjustment}\\
Lemma~\ref{lem:modulus-witness} & \nolinkurl{ThinShell.modulus_ge_of_witness}\\
Proposition~\ref{prop:box-stability} & \nolinkurl{LocalizedSphere.modulus_lower}\\
Theorem~\ref{thm:thin-shell} & \nolinkurl{ThinShell.thin_shell_supplier}\\
Proposition~\ref{prop:stability-lower} &
 \nolinkurl{ThinShell.modulus_lower_thin_shell}\\
Theorem~\ref{thm:stability} & \nolinkurl{Stability.modulus_thin_shell_bracket},
 \nolinkurl{Stability.modulus_logarithmic_upper}\\
Proposition~\ref{prop:conditional} &
 \nolinkurl{InducedMatching.modulus_lower_of_supplier},
 \nolinkurl{Stability.modulus_logarithmic_upper},
 \nolinkurl{InducedMatching.no_supplier_of_sublinear}\\
\bottomrule
\end{tabular}
\caption{Lean declarations: the cone and the stability modulus.}
\label{tab:lean-cone}
\end{table}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{0.26\textwidth}>{\raggedright\arraybackslash}p{0.70\textwidth}@{}}
\toprule
Result & Lean declaration\\
\midrule
Theorem~\ref{thm:approximation} &
 \nolinkurl{Approximation.localized_atom_format_entropy_gap},
 \nolinkurl{Approximation.localized_full_atom_format_entropy_gap},
 \nolinkurl{Approximation.FactorialRate.double_exponential_floor},
 \nolinkurl{Approximation.localized_double_exponential_entropy_gap},
 \nolinkurl{Approximation.localized_full_double_exponential_entropy_gap}\\
Proposition~\ref{prop:polygon-upper} &
 \nolinkurl{Approximation.linear_polygon_entropy_upper}\\
Proposition~\ref{prop:single-polynomial-upper} &
 \nolinkurl{Approximation.Chebyshev.single_polynomial_entropy_upper},
 \nolinkurl{Approximation.Chebyshev.full_single_polynomial_entropy_upper},
 \nolinkurl{Approximation.FullBase.full_base_single_polynomial_upper}\\
Proposition~\ref{prop:one-polynomial-outer-lower} &
 \nolinkurl{Approximation.Corner.SignGrid.full_base_one_polynomial_outer_gap},
 \nolinkurl{Approximation.Corner.SignGrid.full_base_one_polynomial_convex_gap}\\
Theorem~\ref{thm:template-gap} &
 \nolinkurl{Template.Localized.quantified_template_gap},
 \nolinkurl{Template.Localized.full_base_template_gap}\\
Theorem~\ref{thm:lifted-format} &
 \nolinkurl{Template.Localized.plane_explicit_lifted_gap},
 \nolinkurl{Template.Localized.base_explicit_lifted_gap}\\
Theorem~\ref{thm:direct-projection} &
 \nolinkurl{Approximation.Localized.full_base_direct_explicit_gap}\\
\bottomrule
\end{tabular}
\caption{Lean declarations: approximation.}
\label{tab:lean-approx}
\end{table}

\subsection*{Differences between the written and the formal proofs}

The formal proofs follow the written ones except at the following points.

\emph{The family behind Theorem~\ref{thm:main}.} The formal proofs of
Theorem~\ref{thm:main} and of Theorem~\ref{thm:cone} use the palette law of
the cyclic family of Remark~\ref{rem:cyclic}, built from Behrend's sets
without three-term progressions. The box family of
Section~\ref{sec:sphere} is formalized as Lemma~\ref{lem:localized}, and
the formal proofs of Proposition~\ref{prop:box-stability} and of the
approximation theorems use it. The written proof of
Theorem~\ref{thm:main} in Section~\ref{sec:sphere}, which uses the box
family, is not formalized as a separate derivation.

\emph{Projections of semialgebraic sets.} The proof of
Theorem~\ref{thm:cone} uses that a linear image of a semialgebraic set is
semialgebraic. Mathlib does not contain the Tarski--Seidenberg theorem. The
project proves it for the definition above
(\nolinkurl{Entropy.semialgebraicProjection}), by eliminating one real
variable at a time with Sturm sequences and Tarski queries. The
Sturm--Tarski theorem itself is adapted from files of the open-source
Lean project \texttt{real\_closed\_field} by A.~Chavarri Villarello,
P.~Saccomani, S.~Pereira and T.~Mascarenhas; the affected files keep
their authors' copyright headers, and the README of the repository gives
the attribution. The same elimination procedure, with its sizes counted, is
used in Section~\ref{sec:templates}, and the cost functions of
Theorems~\ref{thm:template-gap}, \ref{thm:lifted-format}
and~\ref{thm:direct-projection} are those of the formal procedure.

\emph{Thin shells.} In Lemma~\ref{lem:ts-scale} the text chooses largest
elements of finite sets where the formal proof uses a bounded search, and
it states the bounds for $q$ with the exponent $7/3$ where the formal
proof works with their cubes. The integers $n$ and $q$ and all constants
in Theorem~\ref{thm:thin-shell} and
Proposition~\ref{prop:stability-lower} are the same.

\emph{Statements that are formalized in a different form.}
The formal statement of Lemma~\ref{lem:witness-law} asserts that some
finite law satisfies the three bounds; the formal proof takes the law
\eqref{eq:law}, and each use of the lemma needs only the existence.
Lemma~\ref{lem:localized} is two formal statements: one bounds the four
errors, $\Del$ and $M$ for a finite law, and the other bounds $J$, $\Del$
and $T$ for a point of $C$. Each use of the lemma needs only one of them.
The formal statement of Lemma~\ref{lem:modulus-witness} is its
conclusion, the bound for $\omega(\varepsilon)$. For
Proposition~\ref{prop:polygon-upper} the formal statement gives the format
$(24q+5,1)$, convexity, compactness, the inclusion and the error bound;
the description by at most $24q+4$ half-planes occurs in the formal proof
and not in the statement.

\emph{Statements without a formal counterpart.} Remarks are not
formalized as separate statements, and the statements about the
literature are not formalized at all. In particular the comparison of
Theorem~\ref{thm:stability} with earlier upper bounds is not checked
formally. Lemma~\ref{lem:geometric} corresponds to a formal statement
about compact plane sets with slightly different hypotheses
(\nolinkurl{not_semialgebraic_of_compact_near_linear}), from which the
formal proof of Theorem~\ref{thm:cone} proceeds as in
Section~\ref{sec:cone}.

\subsection*{Verification}

The release was rebuilt from a clean copy with Lean toolchain v4.32.0 and
Mathlib commit \texttt{81a5d257c8e410db227a6665ed08f64fea08e997}, with no
build cache for the project. The Lean kernel checks
every declaration as it is compiled, and no source file disables that
check. No proof is admitted, and the project declares no axioms. The
project has 190 modules. An audit of all its 4774 declarations, of which
3542 are theorems, finds no axioms other than \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}, which are the standard
axioms of Lean and Mathlib. Every module was also replayed in the Lean
kernel with \texttt{leanchecker}, in a separate run for each module. The
source digest and the full verification record are in the file
\texttt{VERIFY.md} of the repository.

\end{document}